\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{1067a85efa26bb2f3a5e640819e68bf517f9f371be7bcabb6d1c339cb7a763b9}

\newcommand{\letterthm}[1]{\renewcommand{\thetheorem}{#1}\renewcommand{\theHtheorem}{main.#1}\addtocounter{theorem}{-1}}
\newcommand{\restorethm}{\renewcommand{\thetheorem}{\thesection.\arabic{theorem}}\renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\OO}{\mathcal O_\Omega}
\newcommand{\In}[1]{I_{#1}}
\newcommand{\Dc}[1]{D_{#1}}
\newcommand{\Ifin}{\mathcal I}
\newcommand{\Rre}{\mathcal R}
\newcommand{\Sor}[1]{S_{#1}}
\newcommand{\Nab}[2]{N(#1,#2)}
\newcommand{\Uo}[1]{\mathrm U(#1)}
\newcommand{\Rs}[1]{R_{#1}}
\newcommand{\Tser}{T}
\newcommand{\nuu}[1]{\nu_{#1}}

\newcommand{\Ln}[1]{L_{#1}}
\newcommand{\Ram}[2]{\mathrm R_{#1}(#2)}
\newcommand{\Elem}[2]{\mathcal E(#1,#2)}
\newcommand{\Gap}[2]{\Gamma(#1,#2)}
\newcommand{\Tst}[3]{\mathrm T(#1,#2,#3)}
\newcommand{\latt}[1]{\Lambda(#1)}
\newcommand{\TrI}[3]{\mathcal T_{#1,#2}(#3)}
\newcommand{\TrA}[2]{\mathsf S_{#1,#2}}
\newcommand{\Qv}[1]{Q_{#1}}
\newcommand{\qv}[2]{q_{#1,#2}}
\newcommand{\red}[1]{\rho_{#1}}
\newcommand{\lcoord}[1]{\ell_{#1}}
\newcommand{\dimp}[1]{d_p(#1)}

\newcommand{\Dif}[1]{\Delta_{#1}}
\newcommand{\Lam}{\Lambda}
\newcommand{\Span}[1]{\langle #1\rangle}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\height}{ht}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Nm}{N}

\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\im}{im}

\title{Adjacent class-number criteria for pseudo-nullity in multiple $\Zp$-extensions}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Adjacent class-number criteria for pseudo-nullity}

\hypersetup{
  pdftitle={Adjacent class-number criteria for pseudo-nullity in multiple Zp-extensions},
  pdfauthor={Yifeng Li},
  pdfsubject={Let K\_infty/K be a Z\_p\textasciicircum s-extension of number fields, s >= 2, and let X be its ordinary unramified Iwasawa module. We give a numerical criterion for pseudo-nullity using two adjacent class numbers in a quotient tower, together with the inertia and decomposition data of the original extension. For a quotient with group Z\_p x Z/p\textasciicircum M, M >= 1, and n >= 0, call the pair admissible if the subgroup p\textasciicircum n Z\_p x 0 lies in the image of inertia at every prime ramifying in K\_infty/K. Write E\_i for the fixed field of p\textasciicircum i Z\_p x 0 and g for the increase of the p-valuation of the class number from E\_n to E\_(n+1). Then X is pseudo-null precisely when some admissible pair satisfies g < (p-1)p\textasciicircum n and g + binom(s-1,2) + w < p\textasciicircum M + s - 1, where w is the sum over the primes above p ramifying in K\_infty/K of their decomposition indices in the quotient multiplied by (their original inertia ranks minus one). The same test holds with g replaced by the p-rank of the norm kernel. If X is not pseudo-null, at least one strict inequality fails at every admissible pair; if X is pseudo-null, there are a basis congruent to the standard one and b, B in N such that along the projections it defines the increase is at most B for every M >= 0 and n >= M+b. We also characterise pseudo-nullity, subject to an additional local decomposition condition, by one equality of orders of adjacent trace cokernels at an existential later offset, and show that in a Z\_p x D-extension, D a finite commutative group, in which p\textasciicircum n Z\_p x 0 lies in the image of every inertia group with nonzero image, one norm kernel of p-rank below (p-1)p\textasciicircum n between the layers n and n+1 controls all later norm kernels. The results are formalised in Lean 4.},
  pdfkeywords={Iwasawa theory, pseudo-null modules, unramified Iwasawa modules, multiple Zp-extensions, class numbers, Greenberg's conjecture, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $K_\infty/K$ be a $\Zp^s$-extension of number fields, $s\ge2$, and let $X$ be its ordinary
unramified Iwasawa module. We give a numerical criterion for pseudo-nullity using two adjacent class
numbers in a quotient tower, together with the inertia and decomposition data of the original
extension. For a quotient with group $\Zp\times\Zm{p^M}$, $M\ge1$, and $n\ge0$, call the pair
admissible if the subgroup $p^n\Zp\times0$ lies in the image of inertia at every prime ramifying in
$K_\infty/K$. Write $E_i$ for the fixed field of $p^i\Zp\times0$ and $g$ for the increase of the
$p$-valuation of the class number from $E_n$ to $E_{n+1}$. Then $X$ is pseudo-null precisely when
some admissible pair satisfies
\[
 g<(p-1)p^n,\qquad g+\binom{s-1}2+w<p^M+s-1,
\]
where $w$ is the sum over the primes above $p$ ramifying in $K_\infty/K$ of their decomposition
indices in the quotient multiplied by (their original inertia ranks minus one). The same test holds
with $g$ replaced by the $p$-rank of the norm kernel. If $X$ is not pseudo-null, at least one strict
inequality fails at every admissible pair; if $X$ is pseudo-null, there are a basis congruent to the
standard one and $b,B\in\N$ such that along the projections it defines the increase is at most $B$
for every $M\ge0$ and $n\ge M+b$. We also characterise pseudo-nullity, subject to an additional
local decomposition condition, by one equality of orders of adjacent trace cokernels at an
existential later offset, and show that in a $\Zp\times D$-extension, $D$ a finite commutative group, in which
$p^n\Zp\times0$ lies in the image of every inertia group with nonzero image, one norm kernel of $p$-rank below $(p-1)p^n$ between the layers $n$ and $n+1$ controls all
later norm kernels. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}


Let $K$ be a number field, $p$ a prime, $G$ the absolute Galois group of $K$, $\pi\colon G\to\Zp^s$,
$s\ge2$, a continuous surjection with fixed field $K_\infty$, and $X=\Uo{\ker\pi}$ the Galois group
of the maximal abelian pro-$p$ extension of $K_\infty$ unramified at all finite places and split at
all real places (\cref{def:ordinary,def:iwasawa}). Write $s=d+2$, $a=d+1$, $c=\binom a2$ and
$\Ln n=(p-1)p^n$. Fix $M\ge1$ and a projection $q\colon G\to\Zp\times\Zm{p^M}$ with
$\ker\pi\subseteq\ker q$, and let $E_i$ be the fixed field of $q^{-1}(p^i\Zp\times0)$. The step from
$E_n$ to $E_{n+1}$ is measured in two ways: by the increase $e(n+1)\tm e(n)$ of the $p$-adic
valuation $e(i)$ of the class number of $E_i$, and by the $p$-rank $t(f)$ of the kernel of the
primary norm $f\colon A_{n+1}\to A_n$ between the $p$-class groups (\cref{sec:conventions}). The
triple $(M,q,n)$ is admissible if $p^n\Zp\times0$ lies in $q(\In P)$ for every maximal ideal $P$ of
$\OO$ with $\pi(\In P)\ne0$. A covering family lists, with repetitions allowed, representatives up
to conjugacy of the maximal ideals over $p$ with nonzero $\pi$-inertia, and its weight $w$ adds, for
each member $P$, the index of $q(\Dc P)$ in $\Zp\times\Zm{p^M}$ times (the rank of the span of
$\pi(\In P)$ minus one) (\cref{def:admissible}). The test asks, for one of the two readings $r$ of
the step,
\[
 r<\Ln n\qquad\text{and}\qquad r+c+w<p^M+a .
\]

\letterthm{A}
\begin{theorem}\label{thm:A}
Let $\pi$ be a lattice projection of rank $d+2$ and $X$ its unramified module.
\begin{enumerate}[label=(\roman*)]
\item There is an Iwasawa structure on $X$ such that, for each
$\varepsilon\in\{\mathrm{rank},\mathrm{val}\}$, $X$ is pseudo-null if and only if $\Gap\pi\varepsilon$
holds, that is, if and only if there are $M\ge1$, $n\in\N$ and a projection
$q\colon G\to\Zp\times\Zm{p^M}$ such that $(M,q,n)$ is admissible, a covering family with weight
$w$, field witnesses at $n$ and a primary norm $f\colon A_{n+1}\to A_n$ with
\[
 r<\Ln n\qquad\text{and}\qquad r+c+w<p^M+a,
\]
where $r=t(f)$ if $\varepsilon=\mathrm{rank}$ and $r=e(n+1)\tm e(n)$ if $\varepsilon=\mathrm{val}$.
\item For every admissible triple $(M,q,n)$ there are field witnesses at $n$ such that every
primary norm $f\colon A_{n+1}\to A_n$ is surjective, $t(f)<\Ln n$ holds if and only if
$e(n+1)\tm e(n)<\Ln n$, and $e(n+1)\tm e(n)=t(f)$ if $t(f)<\Ln n$. In particular, for a given
covering family and primary norm at $(M,q,n)$ the two readings of the test pass or fail together.
\end{enumerate}
\end{theorem}
\restorethm

Conjugation by lifts of the standard basis makes $X$ a module over
$\Rs s=\Zp[[\Tser_0,\dots,\Tser_{s-1}]]$. By \cref{prop:actions} there is exactly one such Iwasawa
structure, and $X$ is finitely generated over $\Rs s$; Kleine \cite[p.~368]{Kleine2016} records that
Greenberg showed that the Galois group of the maximal unramified abelian pro-$p$ extension of a
$\Zp^k$-extension is a finitely generated torsion module over $\Zp[[\Tser_1,\dots,\Tser_k]]$.

\letterthm{B}
\begin{theorem}\label{thm:B}
Let $\pi$ be a lattice projection of rank $d+2$ and $X$ its unramified module.
\begin{enumerate}[label=(\roman*)]
\item There is an Iwasawa structure on $X$ such that, if $X$ is not pseudo-null, then for every
admissible triple $(M,q,n)$ and every covering family with weight $w$ there are field witnesses at
$n$ and exactly one homomorphism $f\colon A_{n+1}\to A_n$ that is a surjective primary norm with
$e(n)+t(f)\le e(n+1)$ and
\[
 \Ln n\le t(f)\quad\text{or}\quad\Bigl[\bigl(\forall\mathfrak q\in\Supp X,\ \height\mathfrak q\le1
 \Rightarrow p\notin\mathfrak q\bigr)\ \text{and}\ p^M+a\le t(f)+c+w\Bigr].
\]
\item There is an Iwasawa structure on $X$ such that, if $X$ is pseudo-null, there are a basis $v$
congruent to the standard basis and $b,B\in\N$ with the following property. For every $M\in\N$, with
$Q=\Qv v$ and $q=\qv vM$, every maximal ideal $P$ of $\OO$ with $\rk_{\Zp}\latt P\ge2$ satisfies
\[
 0<[\Zp^2:Q(\Dc P)]\qquad\text{and}\qquad[\Zp\times\Zm{p^M}:q(\Dc P)]\ \text{divides}\ [\Zp^2:Q(\Dc P)],
\]
the fields $E_i$ of $q$ are finite over $K$, and for every $n\ge M+b$ we have $C_n\subseteq
q(\In P)$ for every maximal ideal $P$ with $\pi(\In P)\ne0$, $\Elem nB$ holds and
$a_{n+2}a_n\le a_{n+1}^2$.
\end{enumerate}
\end{theorem}
\restorethm

By \cref{thm:A}(i), if $X$ is not pseudo-null, at least one strict inequality of the test fails at
every admissible triple, and by \cref{thm:B}(i), if the first holds then no prime of height at most
one in $\Supp X$ contains $p$. If $X$ is pseudo-null, a whole region of triples passes. Precisely, there is an Iwasawa structure on $X$ such that $X$ is pseudo-null if and only if
there are a basis $v$ congruent to the standard basis, $b,M_0\in\N$ with $M_0\ge1$ and a covering
family $(P_i)_{i\in\iota}$ such that for all $M\ge M_0$ and $n\ge M+b$ the map $q=\qv vM$ is a
projection with $\ker\pi\subseteq\ker q$, the triple $(M,q,n)$ is admissible, and, with $w$ the
weight of $(P_i)$ with respect to $q$, there are field witnesses at $n$ and a primary norm
$f\colon A_{n+1}\to A_n$ such that both $r=t(f)$ and $r=e(n+1)\tm e(n)$ satisfy $r<\Ln n$ and
$r+c+w<p^M+a$. Indeed, the structures of \cref{thm:A,thm:B} coincide by \cref{prop:actions}; if $X$
is pseudo-null, the first half of the proof of \cref{thm:A}(i) in \cref{sec:proof-A} applies
verbatim to every $M\ge M_0=B+c+W_0+1$ and $n\ge M+b$, with $v,b,B$ of \cref{thm:B}(ii), its
covering family and its $W_0$, and conversely the triple $(M_0,\qv v{M_0},M_0+b)$ witnesses
$\Gap\pi{\mathrm{rank}}$.

\Cref{thm:C} replaces the two inequalities, subject to an additional local decomposition
condition, by one equality $\card{B_{n+k}}=\card{B_{n+k+1}}$ of orders of cokernels of the trace of
a lift of $(0,p^{M-1})$ on $A_i$ (\cref{def:trace,def:integral-test}), with an existential offset
$k$. Its stabilisation step holds in every tower $\Zp\times D$, $D$ finite commutative, for every
projection $q$ from every layer $n$ with $\Ram qn$
(\cref{lem:stabilization}), and the
case of one variable is classical (\cref{rem:scalar}).

\letterthm{C}
\begin{theorem}\label{thm:C}
Let $\pi$ be a lattice projection of rank $d+2$ and $X$ its unramified module.
\begin{enumerate}[label=(\roman*)]
\item There is an Iwasawa structure on $X$ such that $X$ is pseudo-null if and only if
$\Tst Mqn$ holds for some $M\ge1$, $q$ and $n$, and if and only if there are a basis $v$ congruent
to the standard basis and $b,M_0\in\N$ with $M_0\ge1$ such that $\Tst M{\qv vM}n$ holds for all
$M\ge M_0$ and $n\ge M+b$.
\item There is an Iwasawa structure on $X$ such that, if $X$ is not pseudo-null, then for every
admissible triple $(M,q,n)$ and every $\tau\in G$ with $q(\tau)=(0,p^{M-1})$ satisfying the first
condition of \cref{def:integral-test}, the group $Y/\TrI\tau p{\ker q}$ is infinite, every $E_i/K$
is finite and Galois, and $p\card{B_k}\le\card{B_{k+1}}$ for every $k\ge n$, with $B_i$ formed with
$r=p$.
\end{enumerate}
\end{theorem}
\restorethm

\letterthm{D}
\begin{theorem}\label{thm:D}
Let $D$ be a finite commutative group, $q\colon G\to\Zp\times D$ a projection and $n\in\N$ with
$\Ram qn$. There are field witnesses at $n$ and exactly one homomorphism
$f\colon A_{n+1}\to A_n$ that is a surjective primary norm with
$t(f)<\Ln n\Leftrightarrow e(n+1)\tm e(n)<\Ln n$ and the following property. If $t(f)<\Ln n$, then
there is an isomorphism of groups $J_n/pJ_n\cong\ker f$, $e(n)+t(f)=e(n+1)$, for every continuous
$\Zp$-module structure on $Y$ the module $Y$ is finitely generated over $\Zp$ of rank at most
$t(f)$, and every $E_i$ is finite over $K$ with
\[
 J_{i+1}=pJ_i,\qquad\Elem i{t(f)}\qquad\text{and}\qquad a_{i+2}a_i\le a_{i+1}^2
 \qquad\text{for every }i\ge n.
\]
\end{theorem}
\restorethm

\paragraph{Earlier work.} Greenberg conjectured that for every number field $F$ and every prime
$p$ the Galois group $\widetilde X$ of the pro-$p$ Hilbert class field of the compositum
$\widetilde F$ of all $\Zp$-extensions of $F$ over $\widetilde F$ is a pseudo-null module over
$\Zp[[\operatorname{Gal}(\widetilde F/F)]]$ \cite[Conjecture~(3.5), p.~353]{Greenberg2001}, and for
an imaginary quadratic field and an odd prime he sketched a criterion for pseudo-nullity in the
two-variable tower by a boundedness condition over the layers of the anticyclotomic
$\Zp$-extension \cite[pp.~352--353]{Greenberg2001}. Theorem~1.1 of Cuoco \cite[p.~416]{Cuoco1980}
and, under Itoh's hypotheses (R) and (T) and over a fixed finite range of transverse layers,
Theorem~1.3 of Itoh \cite[p.~3]{Itoh2024} are earlier results on class numbers in two-variable
towers related to \cref{thm:B}(ii), which gives one starting rule $n\ge M+b$ for all transverse
depths $M$, with a conclusion on the adjacent norms.

For a $\Zp^s$-extension with a fixed basis of its group, $s\ge2$, requirebuzz
\cite[Theorem~1, p.~1]{requirebuzz2026} states that pseudo-nullity of $X$ is equivalent to two
normalised elementary-divisor counts of the ordinary $p$-class group $\mathrm{Cl}_n$ (written $C_n$
in the source) of one prescribed finite field for each $n\ge1$ (the field $E_n$ of the source)
tending to $0$, and equivalently to both lying below $1/2$ for infinitely many $n$; for $s=2$ the
counts are $d_0(\mathrm{Cl}_n)/p^{17n}$ and $d_{5n}(\mathrm{Cl}_n)/p^{4n}$ with $d_j(C)=\dim_{\Fp}(p^jC/p^{j+1}C)$. Thus requirebuzz prescribes a sequence
of finite fields for every fixed basis and detects pseudo-nullity by normalised elementary-divisor
counts along that sequence. Our numerical criterion provides a finite positive certificate using one
suitably chosen quotient and two adjacent class numbers, together with local ramification data. The
quotient and the depth of a successful test are existential.

The contribution of this paper consists of the single passing adjacent pair of \cref{thm:A} with
its two inequalities, the lower alternative of \cref{thm:B}(i) and the uniform onset $n\ge M+b$ of
\cref{thm:B}(ii) with its elementary norm conclusion, the multivariable integral test of
\cref{thm:C}, and the threshold of \cref{thm:D} on the rank of one adjacent norm kernel with
$J_{i+1}=pJ_i$ for every later step.

\paragraph{Ideas of the proofs.} By \cref{prop:recurrence} the relation modules along the line
satisfy $J_{n+1}=\nuu nJ_n$, and modulo $p$ the element $\nuu n$ is $\Tser^{\Ln n}$, the first full
cyclotomic block. The quotient $J_n/\nuu nJ_n$ is the norm kernel, and its reduction modulo $p$ is
$J_n/(p,\Tser^{\Ln n})J_n$. If its dimension is less than $\Ln n$, the $\Tser$-adic filtration forces
$\Tser^{\Ln n-1}J_n\subseteq pJ_n$, and the unit constant term of $(\nuu n-\Tser^{\Ln n})/p$ then
gives $\nuu nJ_n=pJ_n$ (\cref{lem:truncation}); the same reduction bounds the rank of $Y$, and this
gives \cref{thm:D}. Write $N=X/\Dif{\ker q}$ for the coinvariants of $X$ in the quotient tower, $W$
for the relative abelianisation of $\ker q$ modulo inertia and complex conjugations inside
$\ker\pi$, and $Y=\Uo{\ker q}$. In $N\to W\to Y$ the first map has a kernel of rank at most $c$,
coming from the exterior square (\cref{lem:commutators}), and a free cokernel of rank $a$, which
enters with the opposite sign; the second map has a kernel spanned by inertia over $p$, of rank at
most $w$ (\cref{prop:weighted}). Hence
\[
 \rk N+a\le\rk W+c\le\rk Y+w+c .
\]
Under the small-kernel hypothesis \cref{thm:D} and \cref{prop:weighted} give finite generation of
$N$ over $\Zp$, and if $X$ is not pseudo-null, \cref{prop:orders} gives $\rk N\ge p^M$, one
contribution for each conductor along the last cyclotomic factor: rank $1$ for the trivial one and
$(p-1)p^j$ for the one of order $p^{j+1}$, in total $1+\sum_{j<M}(p-1)p^j=p^M$. With
$\rk Y\le t(f)$ this explains the two sides of the second inequality of \cref{thm:A}. For the
converse, integral changes of basis $v\equiv e\pmod p$ avoid the support primes of small height and finitely
many inertia lines and planes (\cref{lem:avoidance,lem:plane-inertia}). \Cref{lem:bounded-part}
bounds the reductions of the part of bounded exponent only in terms of the transverse depth;
\cref{lem:uniform-reduction} kills
that part with a fixed number of axis norms once the axis depth has caught up, and this makes $b$
and $B$ independent of $M$.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0193}{\texttt{B0193}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:A}(i) and \cref{thm:B} are the
result \texttt{R0523}, \cref{thm:C} together with \cref{lem:stabilization} and the one-variable case
of \cref{rem:scalar} comes from \texttt{R0522} and \cref{thm:D} from \texttt{R0524}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0074/lean}{\texttt{papers/P0074/lean}} of
\cite{li2026math}, which restates these results and proves the statements whose declarations lie in
it. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Ordinary classes, projections and tests}\label{sec:defs}


\subsection{Conventions}\label{sec:conventions}

All fields, groups and modules lie in one fixed universe of sets. The natural numbers $\N$ contain $0$, and $a\tm b=\max(a-b,0)$ for
$a,b\in\N$. The cardinality $\card Z$ of an infinite set $Z$ and an infinite index $[A:B]$ are put equal
to $0$. Throughout, $p$ is a prime number, $K$ a number field, $\Omega$ an algebraic closure of
$K$ and $G=\Aut_K(\Omega)$ with the Krull topology, inherited by subgroups and quotients. We write $\Zp^s$ for the group of maps $\{0,\dots,s-1\}\to\Zp$
with the product topology and $e_0,\dots,e_{s-1}$ for its standard basis. A \emph{projection} is a
continuous surjective homomorphism on $G$. The groups $\Zp^s$, $\Zp\times D$ and $\Zm{p^M}$ are
written additively, and finite groups are discrete. Finite class groups are written
multiplicatively where Artin reciprocity is stated (\cref{prop:finite-comparison}) and additively
where traces, kernels and multiples by $p$ are formed. In \cref{def:admissible,def:test,def:integral-test}, \cref{thm:A,thm:C} and
\cref{thm:B}(i) the depth $M\ge1$ is the number $m+1$ of the Lean statements; in \cref{thm:B}(ii),
where $M=0$ is allowed, $M$ is their $m$.

Let $\OO$ be the integral closure of $\Z$ in $\Omega$, on which $G$ acts. For a maximal ideal $P$
of $\OO$ the decomposition group is $\Dc P=\{\sigma\in G:\sigma(P)=P\}$ and the inertia group is
$\In P=\{\sigma\in G:\sigma(x)-x\in P\text{ for all }x\in\OO\}\subseteq\Dc P$; $P$ lies over $p$ if
$p\in P$. For a continuous homomorphism $\pi$ from $G$ to $\Zp^s$ and a subgroup $H\le G$ we write
$\latt H$ for the $\Zp$-span of $\pi(H)$, and $\latt P=\latt{\In P}$. The rank $\rk_{\Zp}N$ of a
$\Zp$-module $N$ is the largest number of $\Zp$-linearly independent elements of $N$ when this
number is finite and $0$ otherwise, and $\Supp_RN$ is the set of primes $\mathfrak q$ of $R$ with
$N_{\mathfrak q}\ne0$.

For a number field $F$ let $\Cl(F)$ be the class group of $\mathcal O_F$, $h(F)$ its order,
$A(F)=\Cl(F)[p^\infty]$ its $p$-primary component and $v_p$ the $p$-adic valuation. If $F\subseteq L$
are number fields, a homomorphism $f\colon A(L)\to A(F)$ is a \emph{primary norm} if
$f([I])=[J]$ whenever $I$ and $J$ are nonzero ideals of $\mathcal O_L$ and $\mathcal O_F$ with
$\Nm_{L/F}(I)=J$ and $[I]\in A(L)$, where $\Nm_{L/F}$ is the relative ideal norm. We write
$t(f)=\dim_{\Fp}(\ker f/p\ker f)$.

\begin{definition}\label{def:ordinary}
For a subgroup $H\le G$ and $S\subseteq H$ let $\Nab HS$ be the intersection of all open subgroups
$U$ of $H$ that contain the commutator subgroup of $H$ and $S$ and for which some $k\in\N$ gives
$x^{p^k}\in U$ for all $x\in H$. Let $\Ifin$ be the set of $\sigma\in G$ for which some maximal ideal
$P$ of $\OO$ satisfies $\sigma(x)-x\in P$ for all $x\in\OO$, and $\Rre$ the set of $\sigma\in G$ for
which some ring homomorphism $\iota\colon\Omega\to\C$ satisfies $\iota(\sigma(x))=\overline{\iota(x)}$
for all $x$. Put $\Sor H=H\cap(\Ifin\cup\Rre)$. The \emph{ordinary quotient} $\Uo H$ is the abelian
group $H/\Nab H{\Sor H}$, written additively, and $[x]$ denotes the class of $x\in H$.
\end{definition}

\begin{definition}\label{def:series}
Let $\Rs s=\Zp[[\Tser_0,\dots,\Tser_{s-1}]]$ with the topology of coefficientwise convergence, and
$\Lam=\Rs1$ with $\Tser=\Tser_0$. For $n\in\N$ put
$\nuu n=\sum_{j<p}(1+\Tser)^{p^nj}\in\Lam$ and $\Ln n=(p-1)p^n$. A module $N$ over a commutative
ring $R$ is \emph{pseudo-null} if it is finitely generated and $\height\mathfrak q\ge2$ for every
$\mathfrak q\in\Supp_RN$.
\end{definition}

\subsection{Projections and tests}

\begin{definition}\label{def:iwasawa}
A \emph{lattice projection} of rank $s\ge1$ is a projection $\pi\colon G\to\Zp^s$. Its
\emph{unramified module} is $X=\Uo{\ker\pi}$, and $j\colon\ker\pi\to X$ is $j(x)=[x]$. An
\emph{Iwasawa structure} on $X$ consists of a $\Zp$-module structure and an $\Rs s$-module
structure on the group $X$ such that both scalar multiplications are continuous, the constant
series $a$ acts as $a\in\Zp$, $(1+\Tser_i)\,j(x)=j(gxg^{-1})$ for all $i<s$, $x\in\ker\pi$ and
$g\in G$ with $\pi(g)=e_i$, and $X$ is a finitely generated $\Rs s$-module. Pseudo-nullity of $X$
refers to its $\Rs s$-module structure.
\end{definition}

\begin{definition}\label{def:axis}
Let $D$ be a finite commutative group and $q\colon G\to\Zp\times D$ a projection. For $i\in\N$
put $C_i=p^i\Zp\times0$, $H_i=q^{-1}(C_i)$ and $E_i=\Omega^{H_i}$. When $[E_i:K]$ is finite let
$A_i=A(E_i)$, $a_i=\card{A_i}$ and $e(i)=v_p(h(E_i))$; a statement using $a_i$ asserts that
$[E_i:K]$ is finite for every $i$. Let $Y=\Uo{\ker q}$ and let $J_i\subseteq Y$ be the image of
$\ker q\cap\Nab{H_i}{\Sor{H_i}}$. For $n\in\N$, $\Ram qn$ is the condition that
$C_n\subseteq q(\In P)$ for every maximal ideal $P$ of $\OO$ with $q(\In P)\ne0$. The projection
$q$ has \emph{nonzero finite inertia} if $q(\sigma)\ne0$ for some $\sigma\in\Ifin$.
\end{definition}

\begin{definition}\label{def:elementary}
In the situation of \cref{def:axis}, \emph{field witnesses at $i$} are the facts
$E_i\subseteq E_{i+1}$ and $[E_i:K],[E_{i+1}:K]<\infty$; then $E_{i+1}$ is an $E_i$-algebra by
inclusion, and we consider homomorphisms $f\colon A_{i+1}\to A_i$. For $B\in\N$ let $\Elem iB$ be
the assertion that there are field witnesses at $i$ and exactly one homomorphism
$f\colon A_{i+1}\to A_i$ that is a surjective primary norm with $p\ker f=0$, $t(f)\le B$ and
$e(i)+t(f)=e(i+1)$.
\end{definition}

The uniqueness in $\Elem iB$, and in \cref{thm:B,thm:D}, concerns the whole conjunction of
properties that follows it.

\begin{definition}\label{def:admissible}
Let $\pi$ be a lattice projection of rank $d+2$, and put $a=d+1$ and $c=\binom a2$. For $M\ge1$, a
triple $(M,q,n)$ is \emph{admissible} if $q\colon G\to\Zp\times\Zm{p^M}$ is a projection with
$\ker\pi\subseteq\ker q$ and $n\in\N$ satisfies $C_n\subseteq q(\In P)$ for every maximal ideal $P$
of $\OO$ with $\pi(\In P)\ne0$. A \emph{covering family} is a finite family $(P_i)_{i\in\iota}$ of
maximal ideals over $p$ with $\pi(\In{P_i})\ne0$ such that every maximal ideal $Q$ over $p$ with
$\pi(\In Q)\ne0$ equals $\sigma(P_i)$ for some $i\in\iota$ and $\sigma\in G$; repetitions are
allowed. Its \emph{weight} with respect to $q$ is
\[
 w=\sum_{i\in\iota}\,[\Zp\times\Zm{p^M}:q(\Dc{P_i})]\,\bigl(\rk_{\Zp}\latt{P_i}\tm1\bigr).
\]
\end{definition}

Admissibility concerns the primes ramified under $\pi$, the condition $\Ram qn$ of
\cref{def:axis} those ramified under $q$.

\begin{definition}\label{def:test}
Let $\pi$ be a lattice projection of rank $d+2$ and $\varepsilon\in\{\mathrm{rank},\mathrm{val}\}$.
The \emph{numerical test} $\Gap\pi\varepsilon$ holds if there are $M\ge1$, $n\in\N$ and $q$ such
that $(M,q,n)$ is admissible, a covering family with weight $w$, field witnesses at $n$ and a
primary norm $f\colon A_{n+1}\to A_n$ such that, with $r=t(f)$ if $\varepsilon=\mathrm{rank}$ and
$r=e(n+1)\tm e(n)$ if $\varepsilon=\mathrm{val}$,
\[
 r<\Ln n\qquad\text{and}\qquad r+c+w<p^M+a .
\]
\end{definition}

\begin{definition}\label{def:plane}
Let $\pi$ be a lattice projection of rank $d+2$ and $v=(v_0,\dots,v_{d+1})$ a basis of
$\Zp^{d+2}$ with coordinate functions $v_0^*,\dots,v_{d+1}^*$. Put
$\Qv v=(v_0^*\circ\pi,v_1^*\circ\pi)\colon G\to\Zp^2$ and, for $M\in\N$,
$\qv vM=\red M\circ\Qv v\colon G\to\Zp\times\Zm{p^M}$, where $\red M$ is the identity on the first
coordinate and reduction modulo $p^M$ on the second. The basis $v$ is \emph{congruent to the
standard basis} if $v_i-e_i\in p\Zp^{d+2}$ for every $i$.
\end{definition}

\begin{definition}\label{def:trace}
For a subgroup $H\le G$, $\tau\in G$ and $r\in\N$ let $\TrI\tau rH\subseteq\Uo H$ be the subgroup
generated by the sums $\sum_{i<r}[\tau^ix\tau^{-i}]$ over all $x\in H$ with $\tau^ix\tau^{-i}\in H$
for every $i\in\N$. For a finite Galois extension $F/K$ inside $\Omega$, an element
$\sigma\in\Aut_K(F)$ acts on $A(F)$ by $[I]\mapsto[\sigma(I)]$; let $\TrA\sigma r=\sum_{j<r}\sigma^j$
on $A(F)$. In the situation of \cref{def:axis}, when every $E_i/K$ is finite and Galois, put
$B_i=A_i/\TrA{\sigma_i}r(A_i)$ with $\sigma_i=\tau|_{E_i}$.
\end{definition}

\begin{definition}\label{def:integral-test}
Let $\pi$ be a lattice projection of rank $d+2$, $M\ge1$, $n\in\N$ and
$q\colon G\to\Zp\times\Zm{p^M}$ a homomorphism. The condition $\Tst Mqn$ holds if $(M,q,n)$ is
admissible and there is $\tau\in G$ with $q(\tau)=(0,p^{M-1})$ such that, first, for every maximal
ideal $P$ over $p$ either $\pi(\In P\cap\ker q)=0$ or $q(\tau)\in q(\Dc P)$, and second, every
$E_i/K$ is finite and Galois and $\card{B_{n+k}}=\card{B_{n+k+1}}$ for some $k\in\N$, where $B_i$ is
formed with $r=p$.
\end{definition}

The calligraphic trace $\TrI\tau rH$ is a subgroup of $\Uo H$, the sans-serif
trace $\TrA\sigma r$ an endomorphism of a finite class group; \cref{prop:finite-comparison}(iv)
compares the two.

\section{Ordinary reciprocity and the Iwasawa action}\label{sec:base}


\subsection{Compact modules}\label{sec:compact}

For a finite abelian group $F$ we write $\dimp F=\dim_{\Fp}F/pF$. Every abelian group or module
carrying a topology below has continuous addition, and a \emph{profinite $\Zp$-module} is a compact
Hausdorff totally disconnected $\Zp$-module with continuous scalar multiplication. We use the
following standard facts.

Let $H$ be a topological group, $S\subseteq H$ and $\Nab HS$ as in \cref{def:ordinary}. If $H$ is
compact, then $\Nab HS$ is closed and
contains $S$, $H/\Nab HS$ is commutative and totally separated, and every open set
$V\supseteq\Nab HS$ admits $k$ with $x^{p^k}\in V$ for all $x\in H$, since the defining subgroups of
$\Nab HS$ are open, hence closed, with abelian quotients of $p$-power exponent. For a profinite
$\Zp$-module $M$, a continuous homomorphism $f\colon H\to M$ vanishes on $S$ if and only if
$f=g\circ\mathrm{pr}$ for exactly one continuous homomorphism $g\colon H/\Nab HS\to M$, $\mathrm{pr}$
the quotient map, since the preimages $f^{-1}(U)$ of the open subgroups $U$ of $M$ are defining
subgroups and intersect in $\ker f$. A compact Hausdorff totally disconnected abelian group $M$ has
exactly one $\Zp$-module structure with continuous scalar multiplication if and only if every open
subgroup $U$ admits $n$ with $p^nM\subseteq U$: scalars act modulo $U$ through integer residues,
unique by density of $\Z$ in $\Zp$. If $E$ is an intermediate field of $\Omega/K$ and
$H\le\Aut_E(\Omega)$, then there is a homeomorphic isomorphism of groups from $\Uo H$, formed in
$\Aut_E(\Omega)$ with $E$ in place of $K$, to $\Uo H$, formed in $G$, sending $[x]$ to $[x]$, as the
inclusion $\Aut_E(\Omega)\subseteq G$ preserves the elements of $\Ifin$ and $\Rre$ in both
directions.

For every number field $F$, $\card{A(F)}=p^{v_p(h(F))}$, $A(F)$ being the Sylow $p$-subgroup of
$\Cl(F)$. For number fields $F,L$ and every homomorphism $f\colon A(L)\to A(F)$, counting fibres and
using $\card{\ker f}=\card{p\ker f}\,p^{t(f)}$ gives
\begin{equation}\label{eq:facts-count}
 v_p(h(F))+t(f)\le v_p(h(L))+v_p\bigl(\card{A(F)/f(A(L))}\bigr),\quad\text{with equality if and
 only if }p\ker f=0,
\end{equation}
and likewise $p^{\dimp Z}\le\card Z$ for every finite abelian group $Z$, with equality if and only
if $pZ=0$.

Let $R$ be a compact commutative topological ring and $M$ a compact Hausdorff totally disconnected
$R$-module with continuous scalar multiplication. If a finite set $s\subseteq M$ satisfies
$\Span s+\mathfrak J(R)M=M$, $\mathfrak J(R)$ the Jacobson radical, then $\Span s=M$, by Nakayama's
lemma in the finite quotients by open submodules, which form a base of neighbourhoods of $0$ as
$R$ is compact, and compactness of $\Span s$. Let $M$ be a
profinite $\Zp$-module and $\rho$ a homomorphism from $\Zp^d$ to the multiplicative monoid
$\operatorname{End}_{\Zp}(M)$ with $(v,x)\mapsto\rho(v)x$ continuous. Then there is exactly one
$\Rs d$-module structure on $M$ with continuous scalar multiplication, constants acting through
$\Zp$ and $(1+\Tser_i)x=\rho(e_i)x$ for all $i<d$ and $x\in M$. Indeed, the polynomial action extends
uniquely and continuously to power series as each $\rho(e_i)-1$ is topologically nilpotent: for an
open subgroup $U$, continuity and compactness give $n,e$ with $(\rho(e_i)^{p^n}-1)M\subseteq U$ and
$p^eM\subseteq U$, and then $(\rho(e_i)-1)^{p^ne}M\subseteq U$ by induction on $e$, as
$(1+\Tser)^{p^n}-1\in\Tser^{p^n}+p\Z[\Tser]$.

\subsection{Ordinary reciprocity}

For a number field $F$ with $K\subseteq F\subseteq\Omega$ put $G_F=\Aut_F(\Omega)\subseteq G$, and
form $\Uo{G_F}$ with $F$ in place of $K$. An element $g\in G_F$ is a \emph{Frobenius at} a maximal
ideal $P$ of $\OO$ if $g(x)-x^{\card{\mathcal O_F/v}}\in P$ for all $x\in\OO$, where
$v=P\cap\mathcal O_F$.

\begin{proposition}\label{prop:finite-comparison}
\begin{enumerate}[label=(\roman*)]
\item For number fields $F\subseteq L$ there is exactly one primary norm $f\colon A(L)\to A(F)$,
and $y^{[L:F]}\in f(A(L))$ for every $y\in A(F)$.
\item For every number field $F$ with $K\subseteq F\subseteq\Omega$ there is exactly one
isomorphism $e_F\colon\Uo{G_F}\to A(F)$ with $e_F([g^c])=[v]^c$ whenever $P$ is a maximal ideal of
$\OO$, $g\in G_F$ a Frobenius at $P$, $v=P\cap\mathcal O_F$ and $c\in\N$ with $[v]^c\in A(F)$.
\item Let $L$ be a number field with $K\subseteq L\subseteq\Omega$ and $N\colon\Cl(L)\to\Cl(K)$
a homomorphism with $N([I])=[J]$ whenever $I,J$ are nonzero ideals with $\Nm_{L/K}(I)=J$. Then
$N(e_L([g]))=e_K([g])$ for every $g\in G_L$.
\item Let $E/K$ be finite Galois with $E\subseteq\Omega$, $\sigma\in G$ and $g\in G_E$. Then
$\sigma|_E(e_E([g]))=e_E([\sigma g\sigma^{-1}])$, where $\sigma|_E$ acts on $\Cl(E)$ by
$[I]\mapsto[\sigma(I)]$. Moreover, for $H=G_E$ and $r\in\N$ there is an isomorphism of groups
$\Uo H/\TrI\sigma rH\cong A(E)/\TrA{\sigma|_E}r(A(E))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The relative ideal norm descends to classes and sends an extended class $c$ to $c^{[L:F]}$;
every class contains a nonzero integral ideal. (ii) As $\Uo{G_F}$ is formed with $F$ in place of $K$, we may
take $F=K$. Nyll of Naganori Yamaguchi \cite{Yamaguchi2026Nyll}, revision
\texttt{dd6dad148c10d51f94b4d1972d89a4fcaff89314}, gives a small Hilbert class field
$E\subseteq\Omega$ of $K$, containing every finite abelian $p$-extension unramified at finite
places and split at real places, and the arithmetic Artin isomorphism $\Aut_K(E)\cong\Cl(K)$
sending a Frobenius over $v$ to $[v]$; restriction to $E$ followed by projection to $A(K)$ has
kernel $\Nab G{\Sor G}$ and gives $e_K$. Every finite prime of $K$ admits a prolongation to $\OO$
and an arithmetic Frobenius lift in $G$. If $h(K)=p^ab$ with $p\nmid b$, the $b$-power map takes
$\Cl(K)$ onto $A(K)$, since it kills the prime-to-$p$ component and is an automorphism of $A(K)$;
as every class is a product of prime classes, the prescribed Frobenius powers generate $\Uo G$ and
their images $[v]^c$ generate $A(K)$, whence uniqueness. (iii) For a maximal ideal $P$ with
$w=P\cap\mathcal O_L$ of residue degree $f$ over $v=P\cap\mathcal O_K$, a Frobenius at $P$ in $G_L$
agrees modulo $\In P$ with the $f$-th power of a Frobenius at $P$ in $G$; apply this to the powers
representing primary classes and use $\Nm_{L/K}w=v^f$. (iv) If $g$ is a Frobenius at $P$, then
$\sigma g\sigma^{-1}$ is one at $\sigma(P)$, which gives the first assertion on Frobenius powers;
so $e_E$, composed with the isomorphism $\Uo H\cong\Uo{G_E}$ of \cref{sec:compact}, carries trace
images to trace images.
\end{proof}

\subsection{Ramification}

\begin{lemma}\label{lem:ramification}
\begin{enumerate}[label=(\roman*)]
\item If $\pi\colon G\to\Zp^d$ is a projection and $d>0$, then $\pi(\sigma)\ne0$ for some
$\sigma\in\Ifin$.
\item If $\pi\colon G\to\Zp^d$ is a continuous homomorphism and $P$ a maximal ideal of $\OO$ with
$p\notin P$, then $\pi(\In P)=0$.
\item Let $\pi\colon G\to\Zp$ be a continuous homomorphism with $\pi(\sigma)\ne0$ for some
$\sigma\in\Ifin$ and $\pi(\In Q)=\Zp$ for every maximal ideal $Q$ of $\OO$ with $\pi(\In Q)\ne0$.
Then there is a finite nonempty family $(P_i)_{i\in\iota}$ of maximal ideals of $\OO$ with
pairwise distinct $P_i\cap\mathcal O_K$ and $\pi(\In{P_i})=\Zp$ such that for every maximal
ideal $Q$ with $\pi(\In Q)\ne0$ there are $i\in\iota$ and $g\in G$ with $P_i=g(Q)$ and
$\In{P_i}=g\In Qg^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Otherwise $\pi$ kills $\Ifin$ and, $\Zp^d$ being torsion free, $\Sor G$; as $\ker\pi$ is an
intersection of open subgroups with abelian quotients of $p$-power exponent,
$\Nab G{\Sor G}\subseteq\ker\pi$, and $\Zp^d\ne0$ would be a quotient of the finite group $\Uo G$
of \cref{prop:finite-comparison}(ii). (ii) Let $q$ be the order of
$\mathcal O_K/(P\cap\mathcal O_K)$, $V\le\Zp^d$ open and $E$ the fixed field of $\pi^{-1}(V)$. For
$\sigma\in\In P$, the image of $\sigma$ in the abelian $p$-group $\Aut_K(E)$ is an inertia element at
$P\cap\mathcal O_E$ and satisfies the tame inertia relation $\sigma^{q-1}=1$, because, commuting with a Frobenius, $\sigma^{q-1}$ acts
trivially on the graded pieces of the powers of $P\cap\mathcal O_E$, and an automorphism of order
prime to the residue characteristic with this property is trivial; hence $(q-1)\pi(\sigma)\in V$
for every $V$, and $\pi(\sigma)=0$ as $q>1$. (iii) The set $S=\pi^{-1}(1)$ is compact and
$1\notin S$. Each $g\in S$ moves some $x\in\OO$; finitely many open sets $\{g:g(x)=y\}$ with
$y\ne x$ cover $S$, an inertia element at $P$ in such a set puts $y-x\ne0$ into $P$, and a nonzero
element lies in maximal ideals with only finitely many contractions to $\mathcal O_K$. Every $Q$
with $\pi(\In Q)\ne0$ has $\pi(\In Q)=\Zp$, so $\In Q\cap S\ne\emptyset$, and such $Q$ exist by the
hypothesis on $\sigma$; so their contractions form a finite nonempty set, and over each we choose one
such $Q$ as $P_i$. As $\mathcal O_K$ is the set of $G$-invariants of $\OO$, maximal ideals with the same
contraction are conjugate, $Q=g(P)$ with $\In Q=g\In Pg^{-1}$, which gives the family.
\end{proof}

\subsection{Commutators and the Iwasawa action}

For a topological group $\mathcal G$ let
$[x,y]=xyx^{-1}y^{-1}$, let $\overline{[A,B]}$ be the closure of the subgroup generated by the
$[a,b]$ with $a\in A$, $b\in B$, and let $\mathcal G^{\mathrm{ab}}=\mathcal G/\overline{[\mathcal
G,\mathcal G]}$ with the quotient topology. For a normal subgroup $N$, a $\Zp$-module $X$ with a
topology and an isomorphism of groups $e\colon X\to N$, let $\mathcal D(e)\subseteq X$ be the
closure of the $\Zp$-span of all $x$ with $e(x)=[g,y]$ for some $g\in\mathcal G$, $y\in N$.
Topological $\Zp$-modules below have continuous addition and scalar multiplication.

\begin{lemma}\label{lem:commutators}
\begin{enumerate}[label=(\roman*)]
\item Let $\mathcal G$ be a compact Hausdorff topological group, $V$ a finitely generated Hausdorff topological
$\Zp$-module, $M$ a Hausdorff topological $\Zp$-module, $\rho\colon\mathcal G\to V$ a continuous
surjective homomorphism and $k\colon\ker\rho\to M$ a continuous surjective homomorphism with
$\ker k=\ker\rho\cap\overline{[\mathcal G,\ker\rho]}$. Then there are a $\Zp$-linear map
$f\colon\bigwedge^2_{\Zp}V\to M$ and continuous homomorphisms $a\colon M\to\mathcal G^{\mathrm{ab}}$
and $b\colon\mathcal G^{\mathrm{ab}}\to V$ such that $f(\rho(x)\wedge\rho(y))=k([x,y])$ for all
$x,y\in\mathcal G$ with $[x,y]\in\ker\rho$, $a(k(x))=[x]$ for $x\in\ker\rho$, $b([x])=\rho(x)$,
$\ker a=\im f$, $\ker b=\im a$ and $b$ is surjective.
\item Let $\mathcal G$ and $V$ be as in (i) with $V$ free, $X$ a compact and $W$ a Hausdorff
topological $\Zp$-module, $\rho\colon\mathcal G\to V$ a continuous surjective homomorphism,
$e\colon X\to\ker\rho$ a continuous isomorphism and $w\colon\mathcal G^{\mathrm{ab}}\to W$ a
continuous isomorphism of groups, and put $N=X/\mathcal D(e)$. Then $N$ is finitely generated over
$\Zp$ if and only if $W$ is, and there is a continuous $\Zp$-linear map $\alpha\colon N\to W$ with
$\alpha(x+\mathcal D(e))=w([e(x)])$ such that $\ker\alpha$ is finitely generated of rank at most
$\binom{\rk V}2$, $W/\im\alpha\cong V$ as $\Zp$-modules, and
$\rk N+\rk V=\rk W+\rk\ker\alpha$ if $N$ is finitely generated.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) As $k$ kills $[\mathcal G,\ker\rho]$ and $[xy,z]=[x,[y,z]]\,[y,z]\,[x,z]$, $k([x,y])$ is additive
in each variable and depends only on $\rho(x),\rho(y)$; this alternating pairing is continuous in
each variable, hence $\Zp$-bilinear, and induces $f$. Let $a$, $b$ be induced by $x\mapsto[x]$ and
$\rho$. Then $a\circ f$ kills the $\rho(x)\wedge\rho(y)$; as $\im f$ is compact, the $x\in\ker\rho$
with $k(x)\in\im f$ form a closed subgroup containing $[\mathcal G,\mathcal G]$, so $\ker a=\im f$;
the rest is immediate. (ii) As $X$ is compact, $e$ is a homeomorphism onto $\ker\rho$. The preimage
of $\overline{[\mathcal G,\ker\rho]}$ under $e$ is a closed subgroup, hence a submodule, containing
the generators of $\mathcal D(e)$, and conversely the compact subgroup $e(\mathcal D(e))$ contains
every $[g,y]$ with $y\in\ker\rho$. Hence $N$ is Hausdorff and $k=(x\mapsto x+\mathcal D(e))\circ
e^{-1}$ is a continuous surjective homomorphism with $\ker k=\ker\rho\cap\overline{[\mathcal
G,\ker\rho]}$. Apply (i) to $k$ and $M=N$, make $w\circ a$ and $b\circ w^{-1}$ linear by density
and count ranks, with $\rk\bigwedge^2V=\binom{\rk V}2$.
\end{proof}

\begin{proposition}\label{prop:actions}
\begin{enumerate}[label=(\roman*)]
\item For every closed subgroup $H$ of $G$, the group $\Uo H$ with the quotient topology is
compact, Hausdorff and totally disconnected and has exactly one $\Zp$-module structure with
continuous scalar multiplication.
\item Let $\pi\colon G\to\Zp^d$ be a projection, $d\in\N$, $X=\Uo{\ker\pi}$ and $j(x)=[x]$. There
is a $\Zp$-module structure on $X$ with continuous scalar multiplication for which there is
exactly one $\Rs d$-module structure on $X$ with continuous scalar multiplication such that the
constant series $a$ acts as $a\in\Zp$, $(1+\Tser_i)\,j(x)=j(gxg^{-1})$ for all $i<d$, $g\in G$
with $\pi(g)=e_i$ and $x\in\ker\pi$, and $X$ is a finitely generated $\Rs d$-module.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $H$ is compact; apply \cref{sec:compact}, whose exponent clause gives the scalars. (ii) Give
$X$ the scalars of (i). Dividing $G$ by the image of $\Nab{\ker\pi}{\Sor{\ker\pi}}$ gives an
extension $\mathcal G$ of $\Zp^d$ by $X$ through a homeomorphism $e$; $W=\mathcal G^{\mathrm{ab}}$
has unique continuous scalars by \cref{sec:compact}, its finite quotients being $p$-groups. As
$\In P\cap\ker\pi$ dies in $W$, the image of $\In P$ in $W$ is a continuous image of $\pi(\In P)$
and spans a finitely generated submodule; by \cref{lem:ramification}(ii) and the conjugacy of
maximal ideals with equal contraction (proof of \cref{lem:ramification}(iii)), the sum $D_0$ of these over one $P$ above each prime of $K$
over $p$ contains the image of $\Ifin$. A continuous character $W\to\Zm p$ killing $D_0$ cuts out an
extension of $K$ of degree at most $p$ unramified at all finite places, hence of bounded
discriminant, and Hermite's theorem leaves finitely many of them; as the characters of order $p$ with open kernel containing the closed
subgroup $D_0+pW$ separate its complement from it, $D_0+pW$ is open, and $W$ is finitely generated
by Nakayama's lemma (\cref{sec:compact}). Conjugation by lifts gives a jointly continuous action
$\rho$ of $\Zp^d$ on $X$ by $\Zp$-linear maps with $\rho(\pi(g))j(x)=j(gxg^{-1})$, and
\cref{sec:compact} gives the unique series structure. By \cref{lem:commutators}(ii), $X/\mathcal
D(e)$ is finitely generated over $\Zp$; as $\mathcal D(e)$ is spanned topologically by the
$(\rho(v)-1)x$, it lies in the closed submodule $\mathfrak mX$, $\mathfrak m$ the maximal ideal of
$\Rs d$, and Nakayama's lemma shows that lifts of generators of $X/\mathcal D(e)$ generate $X$.
\end{proof}

\section{Relations along a line and adjacent trace orders}\label{sec:axis}


This section fixes a finite commutative group $D$ and a continuous homomorphism
$q\colon G\to\Zp\times D$, and uses the notation of \cref{def:axis}, which makes sense for such $q$;
$j\colon\ker q\to Y$ is $j(x)=[x]$, and the elements of $\Nab H{\Sor H}$ are called the ordinary
relations of $H$.

\subsection{The relation recurrence}\label{sec:axis-recurrence}

For a $\Zp$-extension, the description of the Galois group of the maximal unramified abelian
$p$-extension of each layer above the layer of total ramification as the quotient of the Iwasawa
module by the product of a fixed submodule with the norm element from that layer of total
ramification is classical
\cite[Proposition~2.4.2, p.~25]{GreenbergBookCh2}.

\begin{proposition}\label{prop:recurrence}
\begin{enumerate}[label=(\roman*)]
\item For every $i$, the subgroup of $G$ fixing $E_i$ is $H_i$, and $E_i/K$ is finite and Galois.
\item Let $n\in\N$ and suppose that $C_n\subseteq q(\In P)$ for some maximal ideal $P$ of $\OO$. Then
for every $l\ge n$ we have $E_n\subseteq E_l$ and $J_l\subseteq J_n$; exactly one homomorphism
$f\colon A_l\to A_n$ is a surjective primary norm with $e(n)+t(f)\le e(l)$ and with equality if and
only if $p\ker f=0$; and exactly one homomorphism $f\colon A_l\to A_n$ is a primary norm for which
there is an isomorphism of groups $J_n/J_l\cong\ker f$.
\item If $q$ is surjective, there is a continuous $\Lam$-module structure on $Y$ for which $Y$ is
finitely generated and $(1+\Tser)\,j(x)=j(gxg^{-1})$ for all $x\in\ker q$ and $g\in G$ with
$q(g)=(1,0)$. If moreover $q$ has nonzero finite inertia, there is such a structure for which, in
addition, every $J_i$ is a $\Lam$-submodule with $Y/J_i$ finite, and $J_{n+1}=\nuu nJ_n$ and
$\card{Y/J_n}=a_n$ for every $n$ with $\Ram qn$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The set $C_i$ is open in $\Zp\times D$, so $H_i$ is an open normal subgroup of $G$; apply
infinite Galois theory.

(ii) We have $H_l\subseteq H_n$. For $z\in H_n$ choose $t\in\In P$ with $q(t)=q(z)$; then
$zt^{-1}\in\ker q$, $t\in H_n\cap\Ifin$, and $t\in H_l$ if $z\in H_l$. By
\cref{prop:finite-comparison} the unique primary norm $f\colon A_l\to A_n$ is the map
$\Uo{H_l}\to\Uo{H_n}$ induced by inclusion. As $z\equiv zt^{-1}$ modulo $\Nab{H_n}{\Sor{H_n}}$, $f$
is surjective, and \eqref{eq:facts-count} gives the assertion on $e$. The maps
$F_i\colon Y\to\Uo{H_i}\cong A_i$ ($i=n,l$) induced by $\ker q\subseteq H_i$ have kernels $J_i$,
$F_l$ is surjective by the same lift, and $f\circ F_l=F_n$. Hence $J_l\subseteq J_n$, and $F_l$
maps $J_n$ onto $\ker f$ with kernel $J_l$.

(iii) Restriction identifies $\Aut_{E_0}(\Omega)$ with $H_0$, and the first coordinate $\pi_0$ of
$q|_{H_0}$ is a projection onto $\Zp$ with kernel $\ker q$ and $\pi_0(g)=1$ if $q(g)=(1,0)$;
transporting the structure of \cref{prop:actions} over $E_0$ by \cref{sec:compact} gives the first
assertion. For the second, let $q$ have nonzero finite inertia, $n\in\N$ with $\Ram qn$ and $g\in G$
with $q(g)=(1,0)$. We show that for all $k\in\N$ and $y\in Y$
\[
 y\in J_{n+k}\iff y=\sum_{i<p^k}j\bigl(g^{p^ni}xg^{-p^ni}\bigr)\text{ for some }x\in\ker q
 \text{ with }j(x)\in J_n .
\]
Over $E_n$, $q(h)=(p^n\pi(h),0)$ defines a projection $\pi\colon H_n\to\Zp$ with $\ker\pi=\ker q$ and
$\pi^{-1}(p^l\Zp)=H_{n+l}$; the inertia groups over $E_n$ are the $\In P\cap H_n$, with
$\pi(\In P\cap H_n)=\{a:(p^na,0)\in q(\In P)\}$, which is $0$ or $\Zp$ by $\Ram qn$, and $\pi$ has
nonzero finite inertia. Ordinary quotients do not change on passing to $E_n$ (\cref{sec:compact}),
elements with equal image under $q$ act equally on $Y$ by conjugation, and $t\in H_n$ with
$\pi(t)=1$ has $q(t)=q(g^{p^n})$. So it suffices to show,
for a projection $\pi\colon G\to\Zp$ with nonzero finite inertia and $\pi(\In P)\in\{0,\Zp\}$ for
all $P$, with $Y=\Uo{\ker\pi}$ and $\Theta_k=\pi^{-1}(k\Zp)$ ($k>0$), that for some $t$ with
$\pi(t)=1$ and $c$ the conjugation by $t$ on $Y$, the map $Y\to\Uo{\Theta_k}$ is continuous and
surjective with kernel a $\Zp$-submodule $J(k)$ satisfying $J(k'l)=(\sum_{i<l}c^{k'i})J(k')$; we
call this the procyclic form, and the displayed equivalence is its case $k'=1$, $l=p^k$.

By \cref{lem:ramification}(iii) choose $P_i$ ($i\in\iota$, finite and nonempty) with
$\pi(\In{P_i})=\Zp$ such that every $Q$ with $\pi(\In Q)\ne0$ is conjugate to some $P_i$ with
conjugate inertia, $g_i\in\In{P_i}$ with $\pi(g_i)=1$, and $t=g_o$ for a fixed $o\in\iota$. Let
$\mathcal G$ be the quotient of $G$ by the image of $\Nab{\ker\pi}{\Sor{\ker\pi}}$, an extension of
$\Zp$ by $e(Y)$ with $e\colon Y\to\mathcal G$ induced by inclusion. As $\In{P_i}\cap\ker\pi$ dies in
$\mathcal G$, the image of $\In{P_i}$ gives a continuous section $r_i\colon\Zp\to\mathcal G$ with $r_i(1)=e(y_i)r_o(1)$, $y_i=j(g_ig_o^{-1})$. Let
$\mathcal S$ be the image of $\Ifin\cup\Rre$; each element $x$ of $\mathcal S$ is trivial when $\pi(x)=0$
(in particular for real conjugations) and otherwise conjugate to some $r_i(a)$. Fix $k>0$ and let $\bar\Theta_k$ be the image of $\Theta_k$. The kernel of
$\Theta_k\to\bar\Theta_k$ lies in every defining open subgroup of the ordinary quotient of
$\Theta_k$, by restriction to $\ker\pi$, so the ordinary relations of $\Theta_k$ are the inverse
image of $\Nab{\bar\Theta_k}{\mathcal S\cap\bar\Theta_k}$. Every element of $\bar\Theta_k$ is
uniquely $e(y)r_o(ka)$, $u_o=r_o(k)$ acts by $c^k$, and $te(y)=e(cy)t$ gives
\[
 u_i=r_i(k)=e(N_ky_i)\,u_o,\qquad N_k=\sum_{j<k}c^j,\qquad
 J(k)=(c^k-1)Y+\sum_{i\in\iota}\Zp N_ky_i .
\]
If $bwb^{-1}=r_i(a)$ with $w\in\bar\Theta_k$, then $b'=r_i(\pi(b))^{-1}b\in\bar\Theta_k$ and
$b'wb'^{-1}$ lies in the closure of the powers of $u_i$. Modulo commutators and $u_o$ the residual
relations in $Y$ are $(c^k-1)Y$, and killing the $u_iu_o^{-1}$ adds exactly the generators
$N_ky_i$; these subgroups are closed, being finite sums of compact images. So
$e(y)r_o(ka)\mapsto y+J(k)$ is a continuous surjection $\bar\Theta_k\to Y/J(k)$ whose kernel, the
closed subgroup generated by the commutators, $u_o$ and the $u_i$, contains $\mathcal S\cap\bar\Theta_k$
by the conjugation just described and consists of ordinary relations, the $u_i$ being images of inertia elements; by
\cref{sec:compact} it is $\Nab{\bar\Theta_k}{\mathcal S\cap\bar\Theta_k}$, so the kernel of
$Y\to\Uo{\Theta_k}$ is $J(k)$. Surjectivity of
$Y\to\Uo{\Theta_k}$ follows from the lift through $\In{P_o}$, and $N_k(c-1)=c^k-1$ and
$\sum_{i<k'l}c^i=(\sum_{i<l}c^{k'i})\sum_{i<k'}c^i$ give $J(k)=N_kJ(1)$ and the recurrence.

Now take the structure of the first assertion. Each $J_i$ is the image of the compact group
$\ker q\cap\Nab{H_i}{\Sor{H_i}}$, hence closed, and stable under $1+\Tser$ as conjugation by $g$
preserves $\Nab{H_i}{\Sor{H_i}}$, hence a $\Lam$-submodule by density of $\N[\Tser]$ in $\Lam$. The
map $F_i$ of the proof of (ii) embeds $Y/J_i$ into $A_i$. If $\Ram qn$ and $q(w)\ne0$ with
$w\in\Ifin\cap\In P$, then $C_n\subseteq q(\In P)$ and $F_n$ is onto by (ii), so
$\card{Y/J_n}=a_n$; as $(1+\Tser)^mj(x)=j(g^mxg^{-m})$, the case $k=1$ of the equivalence is
$J_{n+1}=\nuu nJ_n$.
\end{proof}

\subsection{Stabilisation}\label{sec:proof-C-iii}

Kleine \cite[Theorem~3.6(i), p.~51, Corollary~3.9, p.~55, and Lemma~3.10, pp.~56--57]{Kleine2014}
proved that one equality of orders of adjacent terms persists for inverse limits of finite $p$-groups with compatible $\Lam$-actions
onto which the limit maps from some index on and in which, from that index, each kernel of the
projections is the product of the previous one by an element of $(p,\Tser)$, among them the
$p$-class groups of a $\Zp$-extension and their quotients by
compatible submodules onto which the limit maps; \cref{lem:stabilization} is this situation over
$E_0$, with the submodules given by the trace.

\begin{lemma}\label{lem:stabilization}
Let $q$ be a projection, $n\in\N$ with $\Ram qn$, $\tau\in G$ and $r\in\N$. Then every $E_i/K$ is finite and Galois, and with $Z=Y/\TrI\tau r{\ker q}$ and $B_i$ as in
\cref{def:trace}: $Z$ is finite if and only if $\card{B_k}=\card{B_{k+1}}$ for some $k\ge n$; if
$k\ge n$ and $\card{B_k}=\card{B_{k+1}}$, then $\card{B_j}=\card Z$ for every $j\ge k$; and if $Z$ is
infinite, then $p\card{B_k}\le\card{B_{k+1}}$ for every $k\ge n$.
\end{lemma}

\begin{proof}
By \cref{lem:ramification}(i) applied to the first coordinate of $q$, $q$ has nonzero finite inertia.
By \cref{prop:recurrence}(i) and \cref{prop:finite-comparison}(iv), every $E_i/K$ is finite and
Galois and $B_i\cong\Uo{H_i}/\TrI\tau r{H_i}$. Pass to $E_n$ with the projection $\pi$ and the
procyclic form of the proof of \cref{prop:recurrence}. Conjugation by $\tau$ becomes an automorphism
$\alpha$ of $\Aut_{E_n}(\Omega)$ with $\pi\circ\alpha=\pi$, and the trace cokernels over $E_n$ and
over $K$ agree. The sum $\Sigma$ of the first $r$ powers of the endomorphism of $Y$ induced by $\alpha$ is
continuous with image the trace image $V$, hence closed, and $V$ is stable under $c$ as
$\alpha(t)t^{-1}\in\ker\pi$. With the surjections $f_l\colon Y\to\Uo{\Theta_{p^l}}$, $K_l=\ker f_l$
and the analogous sums $Q_l$, we have $f_l\circ\Sigma=Q_l\circ f_l$, so
\[
 B_{n+l}\cong B'_l=Y/(K_l+V)\qquad(l\in\N).
\]
Let $1+\Tser$ act on $Y$ as $c$ (\cref{sec:compact}); by \cref{prop:recurrence}(iii) over $E_n$
for $(\pi,0)$ with values in $\Zp\times\Zm1$, $Y$ is then a finitely generated $\Lam$-module. Each $K_l$ and $V$ is a closed
$\Lam$-submodule, and $K_{l+1}=\nuu lK_l$ by the procyclic form, with $\nuu l\in(p,\Tser)$. Since
$K_l\subseteq(p,\Tser)^lY$, the $K_l$ are cofinal among the neighbourhoods of zero. If $B'_m$ and
$B'_{m+1}$ are finite of equal order, then
\[
 K_m\subseteq K_{m+1}+V=\nuu mK_m+V ,
\]
so the finitely generated $\Lam$-module $(K_m+V)/V$ equals its product by $\nuu m\in(p,\Tser)$ and is
zero by Nakayama's lemma; thus $K_m\subseteq V$ and $B'_i\cong Y/V$ for every $i\ge m$. If $Y/V$ is
finite, $V$ is open and contains some $K_m$, so $\card{B'_m}=\card{B'_{m+1}}$. If $Y/V$ is infinite,
the surjection $B'_{i+1}\to B'_i$ of finite $p$-groups is not injective by the first case, so
$p\card{B'_i}\le\card{B'_{i+1}}$.
\end{proof}

\begin{remark}\label{rem:scalar}
For $\tau=1$ and $r=p^j$ the trace sums are $p^jx$, so $\TrI1{p^j}{\ker q}=p^jY$ and
$\TrA1{p^j}(A_i)=p^jA_i$. Thus, for $q$ and $n$ as in \cref{lem:stabilization} with $q$ of nonzero
finite inertia and for every $j\in\N$,
every $E_i$ is finite over $K$ and the three assertions of \cref{lem:stabilization} on $Z$ and the
$B_i$ hold with $Z=Y/p^jY$ and $B_i=A_i/p^jA_i$.

The one-variable case is classical: for a $\Zp$-extension, Fukuda
\cite[Theorem~1(1), p.~264]{Fukuda1994} proved that one adjacent equality of orders of $p$-class
groups above the layer from which every ramified prime is totally ramified persists. In our
notation, let $\pi$ be a lattice projection of rank $1$, $X$ its unramified module and
$\lcoord\pi=(\pi,0)\colon G\to\Zp\times\Zm1$, with $E_i$, $a_i$ and $\Ram{\lcoord\pi}n$ formed for
$q=\lcoord\pi$. Then every $E_i$ is finite over $K$, and there is an Iwasawa structure on $X$ such
that: $X$ is pseudo-null if and only if $X$ is finite (the family in \cref{lem:dimension} being
empty for $s=1$), if and only if $a_i\le B$ for some $B$ and all $i$, and if and only if
$\Ram{\lcoord\pi}n$ and $a_{n+1}=a_n$ for some $n$; there is $b$ with $\Ram{\lcoord\pi}n$ for every
$n\ge b$; if $\Ram{\lcoord\pi}n$ and $a_{n+1}=a_n$, then $a_k=\card X$ for every $k\ge n$; and if $X$
is not pseudo-null, then $pa_n\le a_{n+1}$ for every $n$ with $\Ram{\lcoord\pi}n$.
\end{remark}

\section{One small norm kernel}\label{sec:small}


Modulo $p$ the element $\nuu n$ becomes $\Tser^{\Ln n}$, so a small quotient $M/\nuu nM$ leaves a zero
graded piece in the $\Tser$-adic filtration of $M/pM$ and Nakayama's lemma gives $\nuu nM=pM$. Applied to
$J_n$ with \cref{prop:recurrence}, this proves \cref{thm:D}.

\begin{lemma}\label{lem:truncation}
Let $M$ be a finitely generated $\Lam$-module, $n\in\N$ and $U=\nuu nM$; when $M/pM$ is finite, $\dimp M=\dim_{\Fp}M/pM$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $M/U$ is finite and $k\in\N$ is such that $M/pM$ is infinite or $k\le\dimp M$, then
 $\min(\Ln n,k)\le\dimp{M/U}$.
\item If $M/pM$ is finite and $\dimp M\le p^n$, then $\nuu nM\subseteq pM$ and
 $\nuu{n+1}M=pM$.
\item If $M/U$ is finite and $t=\dimp{M/U}<\Ln n$, then $M/pM$ is finite of order $p^t$, and for
 every $\Lam$-module $Z$, every surjective $\Lam$-linear map $f\colon M\to Z$ and every $k\in\N$
 with $t\le p^k$ we have $\nuu{k+1}Z=pZ$, and $Z/\nuu{k+1}Z$ is finite of order at most $p^t$.
\item $M/U$ is finite with $\dimp{M/U}<\Ln n$ if and only if $M/pM$ is finite with
 $\dimp M<\Ln n$. If $M/U$ is finite and $\dimp{M/U}<\Ln n$, then $U=pM$.
\end{enumerate}
\end{lemma}

\begin{proof}
The ring $\Lam$ is local Noetherian with maximal ideal $\mathfrak m\ni p,\Tser$. For
$N\subseteq M$ with $M/(N+pM)$ finite put $r(N)=\dim_{\Fp}M/(N+pM)$, so that this quotient has
order $p^{r(N)}$; if moreover $N+pM\subseteq N'+pM$, then $r(N')\le r(N)$.

\emph{The geometric sum.} In the domain $\Fp[[\Tser]]$ we have $(1+\Tser)^{p^n}=1+y$ with $y=\Tser^{p^n}$, and $y\sum_{j<p}(1+y)^j=(1+y)^p-1=y^p$;
cancelling $y$ gives $\sum_{j<p}(1+\Tser)^{p^nj}=\Tser^{\Ln n}$. The kernel of the reduction
$\Lam\to\Fp[[\Tser]]$ is $p\Lam$, hence
\[
 \nuu n-\Tser^{\Ln n}\in p\Lam,\qquad (1+\Tser)^{p^n}-1-\Tser^{p^n}\in p\Lam .
\]

\emph{The filtration.} Let $x\in\mathfrak m$ and $k\in\N$ with $M/pM$ infinite or
$k\le\dimp M$. We show by induction on $d$ that $\min(d,k)\le r(x^dM)$ whenever $M/(x^dM+pM)$ is
finite. In the step from $d$ to $d+1$, $x^{d+1}M+pM\subseteq x^dM+pM$, so
$M/(x^dM+pM)$ is finite and $r(x^dM)\le r(x^{d+1}M)$. If the inequality is strict, the
induction hypothesis gives $\min(d+1,k)\le\min(d,k)+1\le r(x^{d+1}M)$. If equality holds, the graded piece $(x^dM+pM)/(x^{d+1}M+pM)$ is zero, so
$x^dM\subseteq x(x^dM)+pM$ and Nakayama's lemma gives $x^dM\subseteq pM$. Then $M/pM$ is finite, so
$\min(d+1,k)\le k\le\dimp M=r(0)=r(x^dM)=r(x^{d+1}M)$.

(i) By the first congruence, $U+pM\subseteq\Tser^{\Ln n}M+pM$, so $M/(\Tser^{\Ln n}M+pM)$ is finite and the filtration with $x=\Tser$,
$d=\Ln n$ gives $\min(\Ln n,k)\le r(\Tser^{\Ln n}M)\le r(U)$.

(ii) First, if $M/pM$ is finite, $x\in\mathfrak m$ and $\dimp M\le d$, then $x^dM\subseteq pM$:
the filtration with $k=\dimp M$ gives $r(x^dM)=r(0)$, so $x^dM+pM=pM$. Let
$L=\Tser^{p^n}\Lam+p\Lam$. Then $LM=pM$ by the case $x=\Tser$, $d=p^n$. As $\Ln n\ge p^n$,
the congruences give $\nuu n\in L$ and $(1+\Tser)^{p^n}-1\in L$, so $\nuu nM\subseteq
LM=pM$. Moreover $\nuu n\bigl((1+\Tser)^{p^n}-1\bigr)=(1+\Tser)^{p^{n+1}}-1\in L^2$, and each
$(1+\Tser)^{p^{n+1}j}-1$ is a multiple of it, so
$\nuu{n+1}-p=\sum_{j<p}\bigl((1+\Tser)^{p^{n+1}j}-1\bigr)\in L^2$. Since $L^2M=p^2M$, we get
$\nuu{n+1}M\subseteq pM$ and $pM\subseteq\nuu{n+1}M+p(pM)$, and Nakayama's lemma for $pM$ gives
$\nuu{n+1}M=pM$.

(iii) If $M/pM$ were infinite or $t+1\le\dimp M$, part (i) with $k=t+1$ would give
$t+1=\min(\Ln n,t+1)\le t$. Hence $M/pM$ is finite with $\dimp M\le t$, and
$t=r(U)\le r(0)=\dimp M$, so $\card{M/pM}=p^t$. Part (ii) at $k$ gives $\nuu{k+1}M=pM$;
applying $f$ gives $\nuu{k+1}Z=pZ$, and $f$ induces a surjection $M/pM\to Z/pZ$.

(iv) Suppose first that $M/pM$ is finite with $\dimp M<\Ln n$. By the first claim of (ii),
$\Tser^{\Ln n-1}M\subseteq pM$, so $\Tser^{\Ln n}M\subseteq\Tser(pM)$. By
the first congruence, $\nuu n-\Tser^{\Ln n}=pb$ for some $b\in\Lam$; comparing constant
terms ($\Ln n>0$), $b$ is a unit. Hence $\nuu n\in p\Lam+\Tser^{\Ln n}\Lam$ and $p\in\nuu n\Lam+\Tser^{\Ln n}\Lam$,
which give $U\subseteq pM$ and $pM\subseteq U+\Tser(pM)$; by Nakayama's lemma $U=pM$, so
$\dimp{M/U}=\dimp M$. Conversely, if $M/U$ is finite with $\dimp{M/U}<\Ln n$, part (iii)
gives $M/pM$ finite with $\dimp M=\dimp{M/U}$, and again $U=pM$.
\end{proof}

\subsection*{Proof of \texorpdfstring{\cref{thm:D}}{Theorem D}}\phantomsection\label{sec:proof-D}

Let $D$, $q$, $n$ be as in \cref{thm:D}. By \cref{prop:recurrence}, every $E_i$
is finite over $K$, $Y$ is a finitely generated $\Lam$-module with continuous action, each $J_i$ is a submodule with $Y/J_i$
finite, and at every $i\ge n$ (where $\Ram qi$ holds as $C_i\subseteq C_n$, and
$C_i\subseteq q(\In P)$ for a $P$ with $q(\In P)\ne0$, which exists by \cref{lem:ramification}(i)
applied to the first coordinate of $q$) we have
$J_{i+1}=\nuu iJ_i$, $\card{Y/J_i}=a_i$, field witnesses at $i$, and a surjective primary norm
$f_i\colon A_{i+1}\to A_i$ with $J_i/J_{i+1}\cong\ker f_i$ and $e(i)+t(f_i)\le e(i+1)$, with
equality if and only if $p\ker f_i=0$. Primary norms are unique (\cref{prop:finite-comparison}).
Put $f=f_n$ and $t=t(f)$.

\emph{The first kernel.} Since $J_{n+1}=\nuu nJ_n$, the isomorphism $J_n/J_{n+1}\cong\ker f$ shows
that $J_n/\nuu nJ_n$ is finite with $\dimp{J_n/\nuu nJ_n}=t$. If $t<\Ln n$, then
\cref{lem:truncation}(iv) for $J_n$ gives $\nuu nJ_n=pJ_n$, so
$J_{n+1}=pJ_n$, $J_n/pJ_n\cong\ker f$,
$p\ker f=0$ and $e(n)+t=e(n+1)$. Thus $t<\Ln n$ implies $e(n+1)\tm e(n)=t$,
and since $t\le e(n+1)\tm e(n)$ always, $t<\Ln n\Leftrightarrow e(n+1)\tm e(n)<\Ln n$. As $f$ is the only primary
norm, the uniqueness in \cref{thm:D} holds.

\emph{The rank.} Assume $t<\Ln n$ and fix a continuous $\Zp$-module structure on $Y$. As $Y$ is compact
Hausdorff (\cref{sec:compact}) and $\Lam$ is compact, the finitely generated submodule $J_n$ is
closed, hence a $\Zp$-submodule by density of $\N$ in $\Zp$. Since $p\ker f=0$, $\card{J_n/pJ_n}=\card{\ker f}=p^t$. Lifts of an
$\Fp$-basis of $J_n/pJ_n$ generate $J_n$ by \cref{sec:compact}. As $Y/J_n$ is
finite, hence torsion, $Y$ is finitely generated over $\Zp$ with $\rk_{\Zp}Y=\rk_{\Zp}J_n\le t$.

\emph{Later layers.} For $i\ge n$ let $s_i=\nuu{i-1}\cdots\nuu n$ (so $s_n=1$, the empty product);
multiplication by $s_i$ maps $J_n$ onto $J_i$. As $\dimp{J_n}=t<\Ln n\le\Ln i$,
\cref{lem:truncation}(iv) at index $i$ gives $\nuu iJ_n=pJ_n$; multiplying by $s_i$ gives
$J_{i+1}=\nuu iJ_i=pJ_i$. Hence multiplication by $s_i$ induces a surjection $J_n/pJ_n\to J_i/pJ_i$,
and multiplication by $p$ a surjection $J_i/pJ_i\to J_{i+1}/pJ_{i+1}$. As
$J_i/pJ_i=J_i/J_{i+1}\cong\ker f_i$, we get $p\ker f_i=0$, hence $e(i)+t(f_i)=e(i+1)$ and
$t(f_i)=\dimp{J_i}\le t$. With $a_i=p^{e(i)}$ (\eqref{eq:facts-count}) this gives
$a_{i+1}=p^{t(f_i)}a_i$, and
\[
 a_{i+2}a_i=p^{t(f_{i+1})}a_{i+1}a_i\le p^{t(f_i)}a_ia_{i+1}=a_{i+1}^2 .
\]
Together with uniqueness of primary norms this is $\Elem it$.\qed

The threshold $\Ln n=\varphi(p^{n+1})$ occurs earlier in Gold
\cite[Corollaries~2 and~3, p.~25]{Gold1974}, \cite[Corollary, p.~237]{Gold1975}, for the cyclotomic
$\Zp$-extension of an imaginary quadratic field at an odd prime $p$, as a hypothesis on one increase
$e(j)-e(j-1)$: below $\varphi(p^j)$ for $p$ inert, at most $\varphi(p^j)$ for $p$ split. For the
$\Zp$-extension of an imaginary quadratic field other than $\Q(\sqrt{-1}),\Q(\sqrt{-3})$ in the
ray class fields of powers of one totally ramified prime over an odd split $p$, Fukuda and Komatsu
\cite[Theorem~1.1, Corollary~1.2, p.~296]{FukudaKomatsu2014} proved that once an increase is at
most $1$ all later ones are. In \cref{thm:D}, once $t(f)<\Ln n$, the corresponding persistence is $\Elem i{t(f)}$ for every $i\ge n$.
For a $\Zp$-extension, Kataoka \cite[Proposition~8.1, p.~21]{Kataoka2016} showed that the
Galois group of the maximal unramified abelian pro-$p$ extension of the $\Zp$-extension is finitely
generated over $\Zp$ of rank equal to that of its Galois coinvariants
if and only if one ratio of orders of $p$-class groups of adjacent layers above total ramification
equals $p$ to that rank.

\section{Support and the contribution of every conductor}\label{sec:orders}


\Cref{lem:dimension} describes pseudo-nullity over $\Rs s$ by finite quotients; for $s=d+2$,
\cref{prop:orders} shows that, when $X$ is not pseudo-null, every cyclotomic factor of
$h^{p^m}-1$ adds its degree to the rank of the coinvariants.

\begin{lemma}\label{lem:dimension}
Let $s\ge1$ and let $N$ be an $\Rs s$-module.
\begin{enumerate}[label=(\roman*)]
\item If $N$ is finitely generated and $N/(f_1,\dots,f_{s-1})N$ is finite for some
$f_1,\dots,f_{s-1}\in\mathfrak m$, then $N$ is pseudo-null.
\item If $N$ is pseudo-null, there are $f_1,\dots,f_{s-1}\in\mathfrak m$ with
$N/(f_1,\dots,f_{s-1})N$ finite.
\item If $N$ is finitely generated and some $\mathfrak q\in\Supp N$ with $\height\mathfrak q\le1$
contains $p$, then, with $\bar N=N/pN$, the module $\bar N/(f_1,\dots,f_{s-1})\bar N$ is infinite for
all $f_1,\dots,f_{s-1}\in\mathfrak m$.
\end{enumerate}
\end{lemma}

\begin{proof}
The ring $\Rs s$ is Noetherian local of dimension $s+1$ with residue field $\Fp$, and for a finitely
generated module $N$ and an ideal $I$ we have $\Supp N/IN=\Supp N\cap V(I)$. Call a prime $\mathfrak q$ colon-principal if for each $0\ne a\in\mathfrak q$ there is $b$ with
$\mathfrak q=(a):b$; primes of height at most $1$ are, being minimal over $(a)$. For such
$\mathfrak q$, $\dim\Rs s/\mathfrak q\ge s$ by induction on $s$: let $\varphi\colon\Rs s\to\Rs{s-1}$
kill $\Tser_1$. If $\mathfrak q\subseteq\ker\varphi$, then $\dim\Rs s/\mathfrak q\ge\dim\Rs{s-1}=s$.
Otherwise some $a\in\mathfrak q$ has $\varphi(a)\ne0$, and $\varphi(\mathfrak q)$ lies in a
colon-principal prime $\mathfrak q'=(\varphi(a)):c$ of $\Rs{s-1}$; then $\Tser_1$ is nonzero in the
domain $\Rs s/\mathfrak q$ and $\Rs s/(\mathfrak q+(\Tser_1))$ maps onto $\Rs{s-1}/\mathfrak q'$, so
$\dim\Rs s/\mathfrak q\ge1+(s-1)$. (i) $\Supp N\cap V(f_1,\dots,f_{s-1})$
consists of maximal ideals, so for $\mathfrak q\in\Supp N$ the maximal ideal of $\Rs s/\mathfrak q$ is
minimal over the images of the $f_i$, and Krull's height theorem gives
$\dim\Rs s/\mathfrak q\le s-1$; thus $\height\mathfrak q\ge2$. (ii) By prime avoidance choose
$f_{k+1}\in\mathfrak m$ outside the nonmaximal minimal primes of $\Ann N+(f_1,\dots,f_k)$; nonmaximal
primes above $\Ann N+(f_1,\dots,f_{k+1})$ then have height at least $k+3$, so none remain after
$s-1$ choices, and $N/(f_i)N$, killed by a power of $\mathfrak m$, is finite. (iii) A finite quotient
would make $\bar N$ pseudo-null by (i), while $\mathfrak q\in\Supp N\cap V(p)=\Supp\bar N$.
\end{proof}

We use two facts on lattice actions. Let $N$ be a Hausdorff topological abelian group with a
$\Zp$-module structure and an $\Rs k$-module structure whose scalar multiplication is continuous,
and $\rho$ a homomorphism from $\Zp^k$ to the $\Zp$-linear endomorphisms of $N$ with
$(v,x)\mapsto\rho(v)x$ continuous and $\rho(e_i)x=(1+\Tser_i)x$ for all $i$ and $x$. The $v$ for
which some $r\in\Rs k$ with constant coefficient $1$ satisfies $\rho(v)x=rx$ for all $x$ form the
projection of a closed subset of $\Zp^k\times\Rs k$, closed as $\Rs k$ is compact, which contains
$0$ and the $e_i$ and is stable under sums; hence
\begin{equation}\label{eq:lattice-scalars}
 \text{for every }v\in\Zp^k\text{ there is }r_v\in\Rs k\text{ with constant coefficient }1
 \text{ and }\rho(v)x=r_vx\text{ for all }x\in N.
\end{equation}
Let next $R$ be a compact Noetherian topological commutative ring and a $\Zp$-algebra, $N$ a
Hausdorff topological abelian group with compatible $\Zp$- and $R$-module structures, finitely
generated over $R$, with continuous multiplication by $R$, and $\rho$ a homomorphism from $\Zp^k$ to
the $\Zp$-linear endomorphisms of $N$ with $(v,x)\mapsto\rho(v)x$ continuous. If $v_i\in\Zp^k$ and
$r_i\in R$ satisfy $\rho(v_i)x=r_ix$ for all $i$ in an index set and all $x$, and $\Delta$ is the
$\Zp$-span of $\{\rho(v)x-x:v\in\Span{v_i}_i,\ x\in N\}$, then
\begin{equation}\label{eq:augmentation}
 \Delta=\sum_i(r_i-1)N\quad\text{and }\Delta\text{ is closed.}
\end{equation}
Indeed $\sum_i(r_i-1)N$ is finitely generated, hence compact and closed; it contains $\rho(v)x-x$
for $v=v_i$, for sums by $\rho(u+w)x-x=(\rho(u)-1)\rho(w)x+(\rho(w)-1)x$, and for $\Span{v_i}_i$ by
density, and $(r_i-1)x=\rho(v_i)x-x$.

For a lattice projection $\pi$ with a continuous $\Zp$-module structure on $X$ and a subgroup $H\le G$,
let $\Dif H$ be the closure of the $\Zp$-span of $\{j(gxg^{-1})-j(x):g\in H,\ x\in\ker\pi\}$. For $u$ in
a commutative ring and $k\in\N$ put $\nuu k(u)=\sum_{i<p}u^{p^ki}$, the value at $u$ of the cyclotomic
polynomial $\Phi_{p^{k+1}}$.

\begin{proposition}\label{prop:orders}
\begin{enumerate}[label=(\roman*)]
\item Let $m\in\N$, $R$ a commutative $\Zp$-algebra, $N$ an $R$-module with compatible
$\Zp$-structure, finitely generated over $\Zp$, and $h\in R$. If $N/\nuu k(h)N$ is infinite for every
$k<m$, then $p^m-1\le\rk_{\Zp}N$, and if moreover $N/(h-1)N$ is infinite, then $p^m\le\rk_{\Zp}N$.
\item Let $d,m\in\N$ and let $N$ be an $\Rs{d+2}$-module with compatible $\Zp$-structure, finitely
generated and not pseudo-null. Let $f_1,\dots,f_d\in\mathfrak m$, $h\in\Rs{d+2}$ with
$h-1\in\mathfrak m$, and $W=N/(f_1,\dots,f_d,h^{p^m}-1)N$. Then $W/(h-1)W$ and $W/\nuu k(h)W$ for
$k<m$ are infinite; if $W$ is finitely generated over $\Zp$, then $p^m\le\rk_{\Zp}W$; and if some
$\mathfrak q\in\Supp N$ with $\height\mathfrak q\le1$ contains $p$, then $W/pW$ is infinite.
\item Let $\pi$ be a lattice projection of rank $d+2$. There is an Iwasawa structure on $X$ such
that, if $X$ is not pseudo-null, then for every $m\in\N$ and every projection
$q\colon G\to\Zp\times\Zm{p^{m+1}}$ with $\ker\pi\subseteq\ker q$ for which $X/\Dif{\ker q}$ is
finitely generated over $\Zp$, we have $p^{m+1}\le\rk_{\Zp}X/\Dif{\ker q}$ and $p\notin\mathfrak q$
for every $\mathfrak q\in\Supp X$ with $\height\mathfrak q\le1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Induction on $m$, for all $R$, $N$, $h$. An infinite $\Zp$-module of finite type has an element
$y$ with $ay\ne0$ for all $0\ne a\in\Zp$, since a finitely generated torsion $\Zp$-module is finite;
so its rank is positive, which settles $m=0$. For the step let $v=\nuu m(h)$ and $N'=vN$; then
$N/N'$ is infinite and killed by $v$. The polynomial $F(Z)=\Phi_{p^{m+1}}(Z+1)\in\Zp[Z]$ is monic of
degree $p^m(p-1)$ and Eisenstein at $p$, hence irreducible, and $F(h-1)=v$. For $y\in N/N'$ as
above, the map $\Zp[Z]/(F)\to N/N'$, $\bar P\mapsto P(h-1)y$, is injective: its kernel is an ideal of
the domain $\Zp[Z]/(F)$, which is module-finite over $\Zp$, and a nonzero ideal of it contains some
$0\ne a\in\Zp$, while $ay\ne0$. So $\rk_{\Zp}N\ge p^m(p-1)+\rk_{\Zp}N'$. If $w\in R$ divides
$h^{p^m}-1$, then $v-p=\sum_{i<p}((h^{p^m})^i-1)\in wR$; if moreover $N/wN$ is infinite and $x\in N$
maps to an element $y$ of $N/wN$ with zero annihilator in $\Zp$, then $vx\in N'$ maps to $py$, and
$wN'\subseteq wN$, so $a\mapsto avx$ embeds $\Zp$ into $N'/wN'$. As $\nuu k(h)$ for $k<m$ and $h-1$
divide $h^{p^m}-1$, the hypotheses pass to $N'$, and induction with $p^m(p-1)+p^m=p^{m+1}$ completes
the step; in total
\[
 1+\sum_{j<m}(p-1)p^j=p^m .
\]
(ii) Put $g=h^{p^m}-1\in\mathfrak m$ and let $z\in\mathfrak m$ divide $g$. If $W/zW$ were finite,
then $N/(z,f_1,\dots,f_d)N$, supported in $\Supp W/zW$ because $g\in(z)$, would have maximal support
and be finite, and \cref{lem:dimension}(i) with these $d+1$ elements would make $N$ pseudo-null.
Apply this to $z=h-1$ and to $z=\nuu k(h)$ for $k<m$, which divides $g$ and lies in $\mathfrak m$
since $\nuu k(h)-p\in(h-1)$. The rank bound is (i) for $W$. For the last claim,
\cref{lem:dimension}(iii) with $g,f_1,\dots,f_d$ makes $N/(p,g,f_1,\dots,f_d)N=W/pW$ infinite.

(iii) Take the structure of \cref{prop:actions}; as in its proof, conjugation by lifts gives a
jointly continuous action $\rho$ of $\Zp^{d+2}$ on $X$ with $\rho(\pi(g))j(x)=j(gxg^{-1})$, so
$\rho(e_i)=1+\Tser_i$. We lift $q$ to the lattice. As $\pi$ is a closed quotient map, $q=\alpha\circ\pi$
with $\alpha$ continuous; put $f=(\ell,b)\colon\Zp^{d+2}\to\Zp^2$ with $\ell$ the first coordinate of
$\alpha$, linear by density of $\N$ in $\Zp$, and $b(x)=\sum_ix_iz_i$, $z_i\in\Zp$ lifting the second
coordinate of $\alpha$ at $e_i$. For $v\in\pi(q^{-1}(0,1))$, $b(v)$ is a unit, and $h=b(v)^{-1}v$
gives $f(w+(y-b(w))h)=(\ell(w),y)$. So $f$ is surjective with $f(h)=(0,1)$ and $q=\red{m+1}\circ f\circ\pi$,
$\ker f$ is a direct summand of rank $d$, spanned by some $u_1,\dots,u_d$, and
$\ker(\red{m+1}\circ f)=\ker f+\Zp p^{m+1}h$, that is
$\ker q=\pi^{-1}\Span{u_1,\dots,u_d,p^{m+1}h}$. By \eqref{eq:lattice-scalars} there are $r_i,t$ with
constant coefficient $1$ acting as $u_i$ and $h$, so $\rho(p^{m+1}h)=t^{p^{m+1}}$. As $\pi$ is onto,
\eqref{eq:augmentation} gives
\[
 X/\Dif{\ker q}=X/\bigl(r_1-1,\dots,r_d-1,t^{p^{m+1}}-1\bigr)X ,
\]
and (ii) with $m+1$, $f_i=r_i-1$ and $h=t$ gives the rank bound. A prime $\mathfrak q$ with
$\height\mathfrak q\le1$ containing $p$ would make the reduction modulo $p$ infinite, which is
impossible for a $\Zp$-module of finite type.
\end{proof}

\section{Commutators, inertia and descent to the quotient tower}\label{sec:descent}


This section proves \cref{thm:B}(i) and \cref{thm:C}(ii). Let $\pi\colon G\to\Zp^s$ be a continuous
homomorphism, $X=\Uo{\ker\pi}$, $j(x)=[x]$, and $J\le G$ closed. Put
$W_J=J/\Nab J{\Sor J\cap\ker\pi}$, additively with classes $[x]_W$, let $V_J$ be the $\Zp$-span of
$\pi(J)$ and $\Dif J$ the closure in $X$ of the $\Zp$-span of the $j(gxg^{-1})-j(x)$, $g\in J$,
$x\in\ker\pi$. If $\ker\pi\subseteq J$ we pass through
\[
 X/\Dif J\xrightarrow{\ \alpha\ }W_J\xrightarrow{\ \beta\ }\Uo J,\qquad
 \operatorname{coker}\alpha\cong V_J\ \text{free},\quad \rk\ker\alpha\le\binom{\rk V_J}2,\quad
 \ker\beta\ \text{the closed span of inertia over }p .
\]
A descent through an abelianisation with a commutator error through the exterior square and a
quotient by inertia also appears in \cite[§3]{requirebuzz2026}.

\begin{proposition}\label{prop:weighted}
Let $\pi\colon G\to\Zp^s$ be a continuous homomorphism, $X=\Uo{\ker\pi}$ and $J$ a closed subgroup
of $G$.
\begin{enumerate}[label=(\roman*)]
\item If $\ker\pi\subseteq J$, the image $J_0$ of $\Nab{\ker\pi}{\Sor{\ker\pi}}$ in $J$ is closed and normal in $J$, and
$[x]_W\mapsto[xJ_0]_{\mathrm{ab}}$ defines an isomorphism of topological groups from $W_J$ onto the quotient of
$J/J_0$ by the closure of its commutator subgroup.
\item If $\ker\pi\subseteq J$, then for all continuous $\Zp$-module structures on $X$ and on $W_J$: if $W_J$ is finitely generated
over $\Zp$, then so is $X/\Dif J$, and with $r=\rk V_J$
\[
 \rk(X/\Dif J)+r\le\rk W_J+\binom r2 .
\]
\item Let $D$ be a finite commutative group, $q\colon G\to\Zp\times D$ a projection,
$\ell\colon\Zp^s\to\Zp$ a $\Zp$-linear map with $q(g)_1=\ell(\pi(g))$ for all $g\in G$, $n\in\N$,
and $(P_i)_{i\in\iota}$ a finite family of maximal ideals of $\OO$ over $p$ such that
$C_n\subseteq q(\Dc{P_i})$ and $q(\sigma)_1\ne0$ for some $\sigma\in\In{P_i}$, for every $i$, and
every maximal ideal $Q$ over $p$ with $\pi(\In Q)\ne0$ equals $g(P_i)$ for some $i$ and
$g\in G$. Put $W=W_{\ker q}$ and $Y=\Uo{\ker q}$. For all continuous $\Zp$-module structures
on $W$ and $Y$ there is a continuous surjective $\Zp$-linear map $\beta\colon W\to Y$ with
$\beta([x]_W)=[x]$ for $x\in\ker q$, such that $\ker\beta$ is finitely generated and
\[
 \rk\ker\beta\le\sum_{i\in\iota}[\Zp\times D:q(\Dc{P_i})]\,\bigl(\rk\latt{P_i}\tm1\bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The group $\Nab{\ker\pi}{\Sor{\ker\pi}}$ is closed by \cref{sec:compact} and normal in $G$, as
conjugation by $g\in G$ is a topological automorphism of $\ker\pi$ preserving $\Sor{\ker\pi}$, so
$J_0$ is closed and normal in $J$. Let $b$ be the projection of $J$ onto $(J/J_0)^{\mathrm{ab}}$, the
quotient by the closed commutator subgroup; $\ker b$ is the intersection of the open subgroups
$U\supseteq\ker b$. Such $U$ contains the commutators and $\Sor J\cap\ker\pi=\Sor{\ker\pi}$; by
compactness $x^{p^k}\in U$ for some $k$ and all $x\in\ker\pi$, and $\pi(U)\supseteq p^l\pi(J)$ for
some $l$, as $\pi(U)$ is open in $\pi(J)$. For $x\in J$ and $y\in U$ with $\pi(y)=\pi(x^{p^l})$ we get
$(x^{p^l}y^{-1})^{p^k}\in U$, hence $x^{p^{l+k}}\in U$ as $J/U$ is abelian. So $U$ is among the
subgroups defining $\Nab J{\Sor J\cap\ker\pi}$, and this group lies in $\ker b$. Conversely
$J_0\subseteq\Nab J{\Sor J\cap\ker\pi}$, so $J/J_0\to W_J$ kills the closed commutator subgroup. The
resulting continuous bijection of compact Hausdorff groups is a homeomorphism.

(ii) $\pi$ induces a continuous surjection $\rho\colon J/J_0\to V_J$ (a compact image is its own
span), and $x\mapsto xJ_0$ identifies $X$ with $\ker\rho$. By (i), \cref{lem:commutators} applies to
this extension with abelianisation $W_J$; as $j(gxg^{-1})-j(x)$ corresponds to the commutator of
$gJ_0$ and $xJ_0$, its closed span of commutators is $\Dif J$. It gives
$\alpha\colon X/\Dif J\to W_J$ with $\rk\ker\alpha\le\binom r2$, $\operatorname{coker}\alpha\cong V_J$,
finite generation of $X/\Dif J$ from that of $W_J$ and $\rk(X/\Dif J)+r=\rk W_J+\rk\ker\alpha$.

(iii) Put $J=\ker q$, $B_i=q(\Dc{P_i})$, of finite index as $C_n\subseteq B_i$. For each coset of
$B_i$ choose $t$ with $q(t)$ in it and put $R=t(P_i)$; then $\pi(\In R)=\pi(\In{P_i})$. If
$Q=\sigma(P_i)$ and $q(t)\in q(\sigma)+B_i$, then $t=\sigma sk$ with $s\in\Dc{P_i}$, $k\in J$, and
$t(P_i)=z(Q)$ with $z=\sigma sks^{-1}\sigma^{-1}\in J$.

As $\Nab J{\Sor J\cap\ker\pi}\subseteq\Nab J{\Sor J}$, the identity of $J$ induces a continuous
surjective linear $\beta$ with $\beta([x]_W)=[x]$ whose kernel is the closure of the span of the
$[x]_W$, $x\in\Sor J$ (a continuous $\Zp$-structure is determined by the group, $\Z$ being dense):
any open subgroup of $W$ containing these classes pulls back to an open subgroup defining the
ordinary quotient of $J$, conversely the ordinary quotient kills all these classes, and open
subgroups separate the points of the quotient of $W$ by their closed span.
If $\pi(x)=0$ then $[x]_W=0$. Otherwise $x$ is no complex conjugation, so $x\in\In Q$ with $Q$ over
$p$ by \cref{lem:ramification}(ii), $z(Q)=R$ for a chosen $R$ and some $z\in J$, and
$[x]_W=[zxz^{-1}]_W$ with $zxz^{-1}\in\In R\cap J$. Hence $\ker\beta=\sum_RL_R$, $L_R$ the span of
the classes of $\In R\cap J$; this finite sum is finitely generated (each $L_R$ is, see below), hence closed, and
$\rk\ker\beta\le\sum_R\rk L_R$.

The set $L_R$ is the set of classes of $\In R\cap J$, and $\pi$ induces $L_R\cong\Span{\pi(\In R\cap J)}$:
$\pi$ factors linearly through $W$, and $x,y\in\In R\cap J$ with $\pi(x)=\pi(y)$ give
$x^{-1}y\in\Sor J\cap\ker\pi$. Now $J=\{g:\ell(\pi(g))=0=q(g)_2\}$, $\ell(\latt R)$ has rank one,
$\Span{\pi(\In R\cap J)}\subseteq\ker(\ell|_{\latt R})$ and
$\card D\ker(\ell|_{\latt R})\subseteq\Span{\pi(\In R\cap J)}$, since $\pi(g)$ with $g\in\In R$ in the
kernel gives $g^{\card D}\in\In R\cap J$. So $\rk L_R=\rk\latt{P_i}-1$; sum over the
$[\Zp\times D:B_i]$ ideals above each $P_i$.
\end{proof}

Suppose henceforth that $J$ is normal in $G$. For $\tau\in G$ and $r\in\N$ let $T_W\subseteq W_J$ be generated by the
$\sum_{i<r}[\tau^ix\tau^{-i}]_W$, $x\in J$, and $T_X\subseteq X/\Dif J$ by the classes of the
$\sum_{i<r}j(\tau^ix\tau^{-i})$, $x\in\ker\pi$.

\begin{lemma}\label{lem:trace-comparison}
Let $\pi\colon G\to\Zp^s$ be a continuous homomorphism, $X=\Uo{\ker\pi}$, $J$ a closed normal
subgroup of $G$, $\tau\in G$ and $r\ge1$.
\begin{enumerate}[label=(\roman*)]
\item If $\ker\pi\subseteq J$, then for every continuous $\Zp$-module structure on $X$, the group $(X/\Dif J)/T_X$ is finite if
and only if $W_J/T_W$ is finite.
\item Suppose that for every maximal ideal $P$ of $\OO$ over $p$ either $\pi(\In P\cap J)=0$ or
$\tau\in J\Dc P$. For all continuous $\Zp$-module structures on $W_J$ and $\Uo J$ and every
$\Zp$-linear $\beta\colon W_J\to\Uo J$ with $\beta([x]_W)=[x]$ for $x\in J$ and $\ker\beta$ finitely
generated, $W_J/T_W$ is finite if and only if $\Uo J/\TrI\tau rJ$ is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\alpha\colon A\to B$ be $\Zp$-linear with finitely generated kernel and cokernel, $f,g$
$\Zp$-linear endomorphisms with $\alpha f=g\alpha$, and $a,b,c\in\Zp\setminus0$ with $a\ker\alpha\subseteq\im f$
and $bg(y)-cy\in\im\alpha$ for all $y$. Then $A/\im f$ is finite if and only if $B/\im g$ is; we use
that a finitely generated module killed by a nonzero scalar is finite. If $A/\im f$ is finite, so
are $B/(\im\alpha+\im g)$, killed by $c$, and the image of $A$ in $B/\im g$, a quotient of $A/\im f$.
Conversely, on $E=\{(x,y):\alpha(x)=g(y)\}$, $(x,y)\mapsto y+\im\alpha$ has image killed by $c$,
hence finite; if $y=\alpha(x')$ then $x-f(x')\in\ker\alpha$, whose image in $A/\im f$ is killed by
$a$; so $(x,y)\mapsto x+\im f$ has finite image, the classes of the $x$ with $\alpha(x)\in\im g$,
which have finite index.

(i) Conjugation by $\tau^i$ acts on the diagram: with $\rho$ as in the proof of \cref{prop:weighted}(ii)
it induces $f_i$ on $J/J_0$ with $\rho f_i=\rho$, hence $F_i$ on $X/\Dif J$ and $H_i$ on $W_J$ with
$\alpha F_i=H_i\alpha$, $H_i(y)-y\in\im\alpha$, and $F_i$ fixing $\ker\alpha$: as $f_i(x)x^{-1}\in X$ for all $x$, $f_i(z)z^{-1}$ lies in the
closure of $[J/J_0,X]$ for every $z$ in the closed commutator subgroup of $J/J_0$.
As $T_X$, $T_W$ are the images of $\sum_{i<r}F_i$, $\sum_{i<r}H_i$, the comparison applies with
$a=c=r$, $b=1$.

(ii) Conjugation by $\tau$ preserves $\Sor J$ and $\Sor J\cap\ker\pi$ and induces $F$ on $W_J$, $H$ on
$\Uo J$, with $T_W$, $\TrI\tau rJ$ the images of $\sum_{i<r}F^i$, $\sum_{i<r}H^i$. As the classes
generate, $\beta$ is the map induced by $\Nab J{\Sor J\cap\ker\pi}\subseteq\Nab J{\Sor J}$, with kernel the
closure of the span of the $[x]_W$, $x\in\Sor J$. If $\pi(x)=0$, then $F[x]_W=0=[x]_W$. Otherwise
$x\in\In P$ with $P$ over $p$ and $\tau=zt$, $z\in J$, $t\in\Dc P$; then $y=txt^{-1}\in\In P\cap J$,
$yx^{-1}\in\Sor J\cap\ker\pi$, so $F[x]_W=[zyz^{-1}]_W=[x]_W$. Thus $\sum_{i<r}F^i=r$ on $\ker\beta$,
and the comparison applies with $a=r$, $b=c=1$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:B}(i) and \cref{thm:C}(ii)}{Theorems B(i) and C(ii)}}\label{sec:proof-lower}

Give $X$ the structure of \cref{prop:actions}(ii), which is that of \cref{prop:orders}(iii), and
let $X$ be not pseudo-null, $(M,q,n)$ admissible, $J=\ker q$, $Y=\Uo J$; we apply \cref{prop:orders}
with $m=M-1$. By \cref{lem:ramification}(i) and admissibility, $q$ has nonzero finite inertia and
$\Ram qn$ holds. Fix an arbitrary covering family (one exists, as the primes over $p$ form finitely
many conjugacy classes); it satisfies the hypotheses of \cref{prop:weighted}(iii) with $\ell$ the
first coordinate of the lift of the proof of \cref{prop:orders}(iii).

For \cref{thm:B}(i), \cref{thm:D} gives the field witnesses and the surjective primary norm $f$,
unique by \cref{prop:finite-comparison}, and $e(n)+t(f)\le e(n+1)$ by \cref{prop:recurrence}(ii).
If $t(f)<\Ln n$, then $Y$ is finitely generated of rank at most $t(f)$ (\cref{thm:D}), hence $W_J$
is finitely generated (\cref{prop:weighted}(iii)); $\rk V_J=a$ by the last step of the proof of
\cref{prop:weighted}(iii) with $G$ in place of $\In R$, and \cref{prop:weighted},
\cref{prop:orders}(iii) give the support condition and
\[
 p^M+a\le\rk(X/\Dif J)+a\le\rk W_J+c\le\rk Y+w+c\le t(f)+w+c .
\]

For \cref{thm:C}(ii), take $h,u_1,\dots,u_d$ of the proof of \cref{prop:orders}(iii), so that
$J=\pi^{-1}(U)$ with $U=\Span{u_1,\dots,u_d,p^Mh}$, and $\sigma$ with $\pi(\sigma)=p^{M-1}h$. As
$q(\sigma)=q(\tau)$, $\sigma$ satisfies the hypothesis of \cref{lem:trace-comparison}(ii) and
$\TrI\tau pJ=\TrI\sigma pJ$. If $Y/\TrI\sigma pJ$ were finite, so would be $(X/\Dif J)/T_X$ for
$\sigma$ and $r=p$ (\cref{lem:trace-comparison}, \cref{prop:weighted}(iii)). With $r_i,t\in\Rs{d+2}$
of constant term $1$ acting as $u_i,h$ \eqref{eq:lattice-scalars}, $\Dif J$ is the closure of
$(r_1-1,\dots,r_d-1,t^{p^M}-1)X$ by \eqref{eq:augmentation}, as $\pi$ is onto, and $T_X$ is the
image of $\sum_{i<p}t^{p^{M-1}i}=\nuu{M-1}(t)$. Since $t^{p^M}-1=(t^{p^{M-1}}-1)\nuu{M-1}(t)$ and
finitely generated submodules are compact,
\[
 (X/\Dif J)/T_X\cong X/\bigl(r_1-1,\dots,r_d-1,\nuu{M-1}(t)\bigr)X .
\]
Its $s-1$ generators lie in the maximal ideal, so \cref{lem:dimension} makes $X$ pseudo-null, a
contradiction. Thus $Y/\TrI\tau pJ$ is infinite, and \cref{lem:stabilization} gives the rest.
Started from the equality in $\Tst Mqn$, the same chain shows that $\Tst Mqn$ forces
pseudo-nullity.

\section{A plane satisfying the support and inertia conditions}\label{sec:plane}


This section proves \cref{thm:C}(i). Under pseudo-nullity we choose integral generators
simultaneously avoiding finitely many support primes at each stage and finitely many rational
subspaces arising from inertia. The support condition (\cref{lem:avoidance}) makes the cyclotomic
quotients of $X$, taken after the relations of $v_2,\dots,v_{d+1}$, finite. The inertia condition
(\cref{lem:plane-inertia}) has two jobs: an inertia line on which the first coordinate of $\Qv v$ does
not vanish gives admissibility from a start $n\ge M+l$, and an inertia plane on which $\Qv v$ has
nonzero determinant puts $(0,p^{M-1})$ into the reduced inertia. For a number field $K$ with at least
two independent $\Zp$-extensions, Kleine \cite[Theorem~2.8, p.~375]{Kleine2016} showed that
Greenberg's conjecture for the compositum of all $\Zp$-extensions of $K$ holds if and only if, for some
$\Zp^2$-extension $L$ of $K$, the Galois group of the maximal unramified abelian pro-$p$ extension
of $L$ is pseudo-null and only finitely many primes of $L$ ramify in that compositum, the sufficiency going
back to Minardi \cite[pp.~369 and 371]{Kleine2016}.

For $s\ge1$, $i<s$ and $a\in\N^s$ put $\gamma_i(a)=(1+\Tser_i)\prod_{l<s}(1+\Tser_l)^{pa_l}\in\Rs s$ and
$\varepsilon_i(a)=e_i+pa\in\Qp^s$.

\begin{lemma}\label{lem:avoidance}
Let $d\in\N$, let $Y$ be a pseudo-null $\Rs{d+2}$-module, $\sigma\colon\{0,\dots,d-1\}\to\{0,\dots,d+1\}$
a map, $i\le d+1$, and $S$ a finite set of $\Qp$-subspaces of $\Qp^{d+2}$ of dimension at most $2$.
There are $a_0,\dots,a_{d-1}\in\N^{d+2}$ and $b\in\N^{d+2}$ with the following properties, where
$J\subseteq\Rs{d+2}$ is the ideal generated by the $\gamma_{\sigma(l)}(a_l)-1$, $h=\gamma_i(b)$,
$U$ is the $\Qp$-span of the $\varepsilon_{\sigma(l)}(a_l)$ and $W=U+\Qp\varepsilon_i(b)$:
\begin{enumerate}[label=(\alph*)]
\item $\dim U=d$ and $U\cap V=0$ for every $V\in S$;
\item $\dim W=d+1$ and $W\cap V=0$ for every $V\in S$ of dimension $1$;
\item $Y/(J+(p,h-1))Y$ is finite;
\item there is $n_0$ such that $Y/(J+(\nuu n(h)))Y$ is finite for every $n\ge n_0$, where
$\nuu n(h)=\sum_{j<p}h^{p^nj}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $s=d+2$, $R=\Rs s$ and $x_j=1+\Tser_j$.

Step~1. Let $P\subseteq\Rs r$ be prime with $x_j^{k_j}-1\in P$ for some $k_j>0$, for every $j<r$. Then
$\height P\ge r$, and $\height P\ge r+1$ if $p\in P$. For $r=0$ use $p\ne0$ in $\Zp$. Otherwise write
$\Rs r=\Rs{r-1}[[\Tser_0]]$ and $A=P\cap\Rs{r-1}$, which satisfies the hypothesis in the remaining
variables and contains $p$ if $P$ does. The extension $A[[\Tser_0]]$ is prime, as the kernel of reduction
to $(\Rs{r-1}/A)[[\Tser_0]]$, and $\height A\le\height A[[\Tser_0]]$ because extension of primes is
strictly monotone. As $A$ is finitely generated, $A[[\Tser_0]]=A\Rs r\subseteq P$. Since
$(1+\Tser_0)^{k_0}\ne1$ over $\Rs{r-1}/A$, $A[[\Tser_0]]\subsetneq P$, and
$\height P\ge\height A+1$.

Step~2. Let $\Sigma$ be a finite set of primes of $R$, each of height $<s$, or containing $p$ and of
height $\le s$. Then some $c\in\N^s$ has $\gamma_i(c)-1\notin P$ for all $P\in\Sigma$. By induction,
given $c$ for $\Sigma$ and a new $P$, Step~1 and the bound on $\height P$ give $l$ with $x_l^k\not\equiv1\bmod P$ for all
$k>0$. Put $c(n)=c+n!\,e_l$, so that $\gamma_i(c(n))=\gamma_i(c)x_l^{pn!}$. In a domain, $xy^{pn!}\ne1$
for large $n$ if $x\ne1$ or $y$ has infinite order: if $y^k=1$ with $k>0$, the product is $x$ for $n\ge k$;
if $xy^t=1$, it is $y^{pn!-t}\ne1$ for $n>t$; otherwise it is never $1$. Apply this in $R/Q$,
$Q\in\Sigma\cup\{P\}$, with $x=\gamma_i(c)$, $y=x_l$.

Step~3. If also $\mathcal V$ is a finite set of proper subspaces of $\Qp^s$, $c$ can be chosen with
$\varepsilon_i(c)\notin V$ for $V\in\mathcal V$: for a new $V$ take $l$ with $e_l\notin V$ and the same
$c(n)$, so that $\varepsilon_i(c(n))=\varepsilon_i(c)+pn!\,e_l$; for each $V'$ either $e_l\in V'$ and
$\varepsilon_i(c(n))\notin V'$ persists, or $e_l\notin V'$, and then at most one value of $n!$ gives
$\varepsilon_i(c(n))\in V'$, hence at most one $n\ge1$; in particular membership fails for all large
$n$. Hence, if
$\dim A'<s$ and every $V\in\mathcal V$ has $A'\cap V=0$ and $\dim A'+\dim V<s$, avoiding $A'$ and the
$A'+V$ gives $c$ with $\dim(A'+\Qp\varepsilon_i(c))=\dim A'+1$ and $(A'+\Qp\varepsilon_i(c))\cap V=0$.

Step~4. Let $I=\Ann Y$; primes containing $I$ lie in $\Supp Y$ and have height $\ge2$. By induction on
$k\le d$ choose $a_0,\dots,a_{k-1}$ whose vectors $\varepsilon_{\sigma(l)}(a_l)$ span a space $A'_k$ of
dimension $k$ meeting each $V\in S$ in $0$, such that every prime containing
$J_k=I+(\gamma_{\sigma(l)}(a_l)-1)_{l<k}$ has height $\ge k+2$. For the step, let $\Sigma$ be the set of
minimal primes of $J_k$ of height $<s$; as $\dim A'_k+\dim V\le k+2<s$, Step~3 gives $a_k$. A prime $P$
of height $<s$ containing $J_{k+1}$ contains some $Q\in\Sigma$, and $Q\ne P$ because
$\gamma_{\sigma(k)}(a_k)-1\notin Q$, so $\height P\ge k+3$. For $k=d$ this is (a), and primes containing
$I+J$ have height $\ge s$.

Step~5. As $\height\mathfrak m=\dim R=s+1$, the set $\mathcal T$ of nonmaximal primes containing $I+J$
consists of minimal primes of $I+J$ of height $s$, and is finite. Step~3 with $A'=U$, the lines of $S$
and $\Sigma=\{P\in\mathcal T:p\in P\}$ gives $b$ with (b) and $h-1\notin P$ for $P\in\Sigma$. If an ideal
$\mathfrak a$ lies in no $P\in\mathcal T$, the support of $Y/(J+\mathfrak a)Y$ is contained in $\{\mathfrak m\}$, so a power of $\mathfrak m$
annihilates this finitely generated module, which is therefore finite. For $\mathfrak a=(p,h-1)$ this is (c). For
(d) let $P\in\mathcal T$ and work in $R/P$. If $p=0$ there, $\nuu n(h)=(h-1)^{\Ln n}\ne0$. If $p\ne0$ and
$\nuu n(h)=0$ for some $n$, then $h^{p^{n+1}}=1$ and $\nuu{n'}(h)=p\ne0$ for $n'>n$. So for large $n$,
$\mathfrak a=(\nuu n(h))$ lies in no $P\in\mathcal T$.
\end{proof}

For a basis $v$ of $\Zp^{d+2}$, viewed in $\Qp^{d+2}$, put $U_v=\Qp v_2+\dots+\Qp v_{d+1}$ and
$W_v=U_v+\Qp v_1$.

\begin{lemma}\label{lem:plane-inertia}
Let $\pi$ be a lattice projection of rank $d+2$.
\begin{enumerate}[label=(\roman*)]
\item There is a finite set $S$ of $\Qp$-subspaces of $\Qp^{d+2}$ of dimension at most $2$ such that for
every basis $v$ of $\Zp^{d+2}$ with $U_v\cap V=0$ for all $V\in S$ and $W_v\cap V=0$ for all $V\in S$ of
dimension $1$ there are $l,L\in\N$ with the following property. For all $M,n\in\N$ with $M+l\le n$ and
every maximal ideal $P$ of $\OO$ with $\pi(\In P)\ne0$, with $q=\qv vM$: $C_n\subseteq q(\In P)$, and if
$L<M$, then $\pi(\In P\cap\ker q)=0$ or $(0,p^{M-1})\in q(\In P)$.
\item Let $v$ be a basis of $\Zp^{d+2}$, $P$ a maximal ideal of $\OO$, $m,n\in\N$, $Q=\Qv v$ and
$q=\qv v{m+1}$. If $\rk_{\Zp}\latt P\ge2$, $C_n\subseteq q(\In P)$, and $\pi(\In P\cap\ker q)=0$ or
$(0,p^m)\in q(\In P)$, then $[\Zp^2:Q(\Dc P)]>0$ and $[\Zp\times\Zm{p^k}:\qv vk(\Dc P)]$ divides
$[\Zp^2:Q(\Dc P)]$ for every $k\in\N$.
\end{enumerate}
\end{lemma}

\begin{proof}
The images under $Q=\Qv v$ of $\In P$ and $\Dc P$ are compact, hence closed subgroups $\Gamma$ of
$\Zp^2$. If $x\in\Gamma$ has $x_1\ne0$, then $\Gamma$ contains an element with first coordinate
$p^{v_p(x_1)}z$ for every $z\in\Zp$, and taking $p^M$-th multiples gives $\red M(\Gamma)\supseteq C_n$
for $n\ge M+v_p(x_1)$. If moreover $y\in\Gamma$ has $\delta=x_1y_2-y_1x_2\ne0$, then
$x_1y-y_1x=(0,\delta)$ puts every $(0,p^{v_p(\delta)}z)$ into $\Gamma$, so $(0,p^{M-1})\in\red M(\Gamma)$
if $v_p(\delta)<M$, and $\red M$ preserves the index of $\Gamma$ if $v_p(\delta)\le M$.

(i) Only finitely many ideals of $\mathcal O_K$ contain $p$. Above each one that lies below a
maximal $P$ with $\pi(\In P)\ne0$ fix one such $P_j$, some $x_j\in\In{P_j}$ with $\pi(x_j)\ne0$ and,
if possible, $y_j\in\In{P_j}$ with $\pi(y_j)\notin\mathcal L_j=\Qp\pi(x_j)$; let $S$ consist of the
$\mathcal L_j$ and the $\mathcal L_j+\Qp\pi(y_j)$. As $v_0^*\pi(g)=0$ implies $\pi(g)\in W_v$, the
avoidance gives $v_0^*\pi(x_j)\ne0$, and either $\pi$ vanishes on $\In{P_j}\cap\ker(v_0^*\pi)$ (no
$y_j$) or $\delta_j=\det(Q(x_j),Q(y_j))\ne0$, since otherwise
$v_0^*\pi(x_j)\pi(y_j)-v_0^*\pi(y_j)\pi(x_j)$ would be a nonzero element of
$U_v\cap(\mathcal L_j+\Qp\pi(y_j))=0$. Let $l$ and $L$ be the maxima of the $v_p(v_0^*\pi(x_j))$ and of
the $v_p(\delta_j)$ ($0$ if there are none). A maximal $P$ with $\pi(\In P)\ne0$ contains $p$ by
\cref{lem:ramification}(ii); maximal ideals of $\OO$ above the same ideal of $\mathcal O_K$ are
conjugate under $G$, so $P=g(P_j)$ and $\In P=g\In{P_j}g^{-1}$ for some $j$ and $g\in G$, which
changes no image in an abelian group. Apply the first paragraph to $\Gamma=Q(\In P)$, $x=Q(x_j)$,
$y=Q(y_j)$, noting $\ker q\subseteq\ker(v_0^*\circ\pi)$.

(ii) Take $g\in\In P$ with $q(g)=(p^n,0)$. Since $\ker q$ is the set of $g'$ with $v_0^*\pi(g')=0$ and
trivial second coordinate of $q(g')$, the rank count in the proof of \cref{prop:weighted}(iii) with
$\ell=v_0^*$ gives $\rk\latt{\In P\cap\ker q}=\rk\latt P-1\ge1$, so the first alternative fails and
some $t\in\In P$ has $Q(t)=(0,y)$ with $y\equiv p^m\bmod p^{m+1}$. With $x=Q(g)$ and $\delta=p^ny$,
the first paragraph at $M=\lambda=v_p(\delta)$ shows that $[\Zp^2:Q(\Dc P)]$ equals the index of
$\qv v\lambda(\Dc P)\supseteq C_{\lambda+n}$, hence is finite and positive, and the index of each
surjective image $\red k(Q(\Dc P))=\qv vk(\Dc P)$ divides it.
\end{proof}

\subsection{\texorpdfstring{Proof of \protect\cref{thm:C}(i)}{Proof of Theorem C(i)}}\label{sec:proof-C-i}

By \cref{prop:actions} the Iwasawa structure on $X$ is the one of \cref{sec:proof-lower}, whose last
sentence shows that $\Tst Mqn$ forces pseudo-nullity; the uniform condition gives $\Tst Mqn$ for
$M=M_0$, $q=\qv v{M_0}$ and $n=M_0+b$.

Conversely, let $X$ be pseudo-null. \Cref{lem:avoidance} with $\sigma(l)=l+2$, $i=1$ and the set $S$
of \cref{lem:plane-inertia}(i) gives vectors $a_j$ and $\beta$ (called $b$ there), and hence $v_0=e_0$, $v_1=e_1+p\beta$,
$v_{j+2}=e_{j+2}+pa_j$, a basis of $\Zp^{d+2}$ congruent to the standard basis because its matrix
reduces to the identity modulo $p$, with $U_v=U$ and $W_v=W$; by \cref{def:iwasawa}, lifts of
$v_{j+2}$ and $v_1$ act as $r_j=\gamma_{j+2}(a_j)$ and $h=\gamma_1(\beta)$. Take $l,L$ from
\cref{lem:plane-inertia}(i), put $M_0=\max(n_0,L)+1$, and let $M\ge M_0$, $n\ge M+l$, $q=\qv vM$ and
$\tau$ with $\pi(\tau)=p^{M-1}v_1$, so that $q(\tau)=(0,p^{M-1})$ and
\[
 \ker q=\pi^{-1}\Bigl(\sum_j\Zp v_{j+2}+p^M\Zp v_1\Bigr)\supseteq\ker\pi .
\]
As $M>L$, \cref{lem:plane-inertia}(i) gives admissibility and the local condition of
\cref{def:integral-test} for the projection $q$, hence, with \cref{lem:ramification}(i), nonzero
finite inertia of $q$ and $\Ram qn$. By the closed description in \cref{sec:proof-lower}, the module
$(X/\Dif{\ker q})/T_X$ for $\tau$ and $r=p$ is $X/\bigl((r_j-1)_j,\nuu{M-1}(h)\bigr)X$, finite by
\cref{lem:avoidance}(d) since $M-1\ge n_0$. As there, \cref{lem:trace-comparison} and
\cref{prop:weighted}(iii) make $Y/\TrI\tau p{\ker q}$ finite, and \cref{lem:stabilization} gives an index
$n+k\ge n$ with $\card{B_{n+k}}=\card{B_{n+k+1}}$, so $\Tst M{\qv vM}n$ holds for all $M\ge M_0$ and $n\ge M+l$, which is the uniform condition with $b=l$.

\section{Uniform bounds and the numerical criterion}\label{sec:uniform}


This section proves \cref{thm:B}(ii) and then \cref{thm:A}. For pseudo-null $X$ the basis $v$ of
\cref{lem:avoidance} reduces the problem to a module $N$ over $\Rs{d+2}$ on which $v_1$ acts by a
series $h$. The part $V$ of $N$ of bounded $p$-power exponent has reduction modulo $(p,h^{p^M}-1)$ of
order at most $\card{V/(p,h-1)V}^{p^M}$ (\cref{lem:bounded-part}), and \cref{lem:uniform-reduction}
kills its image by a fixed number of axis norms at axis depth $M$ plus a constant.

\subsection{\texorpdfstring{Proof of \protect\cref{thm:B}(ii)}{Proof of Theorem B(ii)}}\label{sec:proof-upper}

\begin{lemma}\label{lem:bounded-part}
Let $R$ be a Noetherian local ring with finite residue field, $N$ a finitely generated $R$-module
such that every prime of $\Supp_RN$ other than the maximal ideal is a minimal prime over
$\Ann_RN$, and $h\in R$ such that $N/(p,h-1)N$ is finite. Then there is $e\in\N$ such that, with
$V=\{x\in N:p^ex=0\}$ and $Q_m=V/(p,h^{p^m}-1)V$ for $m\in\N$, the group $N/(V+pN)$ is finite
and, for every $m\in\N$, $Q_m$ is finite and $\card{Q_m}\le\card{Q_0}^{p^m}$.
\end{lemma}

\begin{proof}
We use twice the following fact: a finitely generated $R$-module is finite exactly when its support
is contained in $\{\mathfrak m\}$, $\mathfrak m$ the maximal ideal, since in either case a power of
$\mathfrak m$ annihilates it (for a finite module, $R/\Ann$ is a finite local ring) and its
successive quotients are finite-dimensional over the finite residue field.
Let $I=\Ann_RN$ and choose $e$ with $(\sqrt I)^e\subseteq I$. For $r\in R$ and $V_r=\{x:r^ex=0\}$,
the quotient $N/(V_r+rN)$ is finite, since by the fact it suffices that every prime $\mathfrak q$ in
its support is maximal. Such $\mathfrak q$ contains $r$ and $I$; if it were not maximal it would be
minimal over $I$, and no minimal prime $P$ of $I$ with $r\notin P$ lies in $\mathfrak q$. A product of
elements of $P\setminus\mathfrak q$ over these finitely many $P$ gives $y\notin\mathfrak q$ with $ry$
in every minimal prime of $I$, so $(ry)^e\in I$, $y^eN\subseteq V_r$, so $y^e$ annihilates
$N/(V_r+rN)$ and $y\in\mathfrak q$, a contradiction. The case $r=p$ is the first assertion. The
support of $V/(p,h-1)V$ lies in that of the finite module $N/(p,h-1)N$, hence in $\{\mathfrak m\}$, so
$V/(p,h-1)V$ is finite by the fact. Modulo $p$ we have $h^{p^m}-1\equiv(h-1)^{p^m}$. Put
$U_k=pV+(h-1)^kV$, so that $Q_m=V/U_{p^m}$, and fix representatives in $V$ of the classes of $V/U_1$
and of $V/U_k$. On these representatives $(x,y)\mapsto x+(h-1)y$ defines a surjective map of sets
$V/U_1\times V/U_k\to V/U_{k+1}$, because $(h-1)U_k\subseteq U_{k+1}$; hence
$\card{V/U_k}\le\card{V/U_1}^k$ by induction from $U_0=V$, and $k=p^m$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:uniform-reduction}
Let $R$, $N$ and $h$ be as in \cref{lem:bounded-part}. For all $a,c\in\N$ there are $b,B\in\N$
with the following property. Let $m\in\N$, let $Y$ be a finitely generated $\Lam$-module and
$f\colon N\to Y$ an additive map such that $f((h^{p^m}-1)x)=0$ for all $x\in N$, for every
$t\in\Lam$ there is $r\in R$ with $f(rx)=tf(x)$ for all $x\in N$, and there are
$z_1,\dots,z_{p^a}\in Y$ such that every $y\in Y$ equals $z_i+f(x)+pu$ for some $i$, some $x\in N$
and some $u\in Y$. Let $(J_n)_{n\in\N}$ be $\Lam$-submodules of $Y$ such that, for every $n\ge m+c$,
$Y/J_n$ is finite and $J_{n+1}=\nuu nJ_n$. Then $J_{n+1}=pJ_n$ and
$\card{Y/J_{n+1}}\le p^B\card{Y/J_n}$ for every $n\ge m+b$.
\end{lemma}

\begin{proof}
We first prove the following assertion. Let $n_0,e,B\in\N$, let $Y$ be a finitely generated $\Lam$-module with submodules $J_n$,
$n\ge n_0$, such that $Y/J_n$ is finite and $J_{n+1}=\nuu nJ_n$ for every $n\ge n_0$, and let
$W\subseteq Y$ be a submodule with $p^eW=0$ such that $W/pW$ and $Y/(W+pY)$ are finite,
$\card{W/pW}\le p^{p^{n_0}}$ and $\card{Y/(W+pY)}\le p^B$. Then for every $n\ge n_0+e$ the group
$J_n/pJ_n$ is finite with $\card{J_n/pJ_n}\le p^B$, and if
moreover $B<\Ln n$, then $J_{n+1}=pJ_n$ and $\card{Y/J_{n+1}}\le p^B\card{Y/J_n}$.

Since $\dimp W\le p^{n_0}\le p^i$ for $i\ge n_0$, \cref{lem:truncation} gives $\nuu iW\subseteq pW$
for every $i\ge n_0$. By induction on $k$, the product $s_k=\nuu{n_0+k-1}\cdots\nuu{n_0}$ satisfies
$J_{n_0+k}=s_kJ_{n_0}$ and $s_kW\subseteq p^kW$; for $s=s_e$ this gives $sW=0$. Put $Z=Y/W$ and let
$U$ be the image of $J_{n_0}$ in $Z$, a submodule of finite index. Then
$\card{U/pU}\le\card{Z/pZ}$: on fixed representatives in $Z$ of the classes of $Z/pZ$ and of $Z/U$,
$(x,y)\mapsto x+py$ defines a surjective map of sets $Z/pZ\times Z/U\to Z/pU$, so
$\card{Z/U}\card{U/pU}=\card{Z/pU}\le\card{Z/pZ}\card{Z/U}$.
Since $sW=0$, multiplication by $s$ induces a surjection $U\to sJ_{n_0}=J_{n_0+e}$, hence a
surjection $U/pU\to J_{n_0+e}/pJ_{n_0+e}$, and $Z/pZ\cong Y/(W+pY)$. Therefore
$\card{J_{n_0+e}/pJ_{n_0+e}}\le p^B$. For $n\ge n_0+e$ the module $J_n$ is the image of
$J_{n_0+e}$ under multiplication by a product of norms, so $\card{J_n/pJ_n}\le p^B$. If $B<\Ln n$,
then $\dimp{J_n}\le B<\Ln n$, and \cref{lem:truncation} gives $\nuu nJ_n=pJ_n$, so
$J_{n+1}=pJ_n$ and $\card{Y/J_{n+1}}=\card{Y/J_n}\card{J_n/pJ_n}\le p^B\card{Y/J_n}$.

We now prove the lemma. Let $e$, $V$ and $Q_m$ be as in \cref{lem:bounded-part}, put
$B=a+\dimp{N/V}$, where $\dimp{N/V}=\dim_{\Fp}N/(V+pN)$ is finite by \cref{lem:bounded-part},
choose $D\ge c$ with $\card{Q_0}\le p^{p^D}$, and choose $b\ge D+e$ with $B<p^b$. Let $m,Y,f,(J_n)$ be
as in the statement and $n\ge m+b$. The set $W=f(V)$ is a $\Lam$-submodule of $Y$, because every
$t\in\Lam$ acts on $f(N)$ through some $r\in R$ and $rV\subseteq V$, and $p^eW=0$. Sending a pair
$(i,x)$ to the class of $z_i+f(x)$ defines a surjection from
$\{1,\dots,p^a\}\times N/(V+pN)$ onto $Y/(W+pY)$, so
$Y/(W+pY)$ is finite with $\card{Y/(W+pY)}\le p^a\,p^{\dimp{N/V}}=p^B$. The surjection $f\colon V\to W$ kills
$(h^{p^m}-1)V$ and maps $pV$ into $pW$, so it induces a surjection from the finite group $Q_m$ onto $W/pW$, which is therefore finite, and
\[
 \card{W/pW}\le\card{Q_m}\le\card{Q_0}^{p^m}\le p^{p^{m+D}}.
\]
We apply the assertion above with $n_0=m+D\ge m+c$: its hypotheses hold, $n\ge m+D+e$, and
$B<p^b\le p^n\le\Ln n$, so the assertion gives the conclusion.
\end{proof}

We return to the proof of \cref{thm:B}(ii). Let $\pi$ be a lattice projection of rank $d+2$, take
on $X$ the Iwasawa structure of \cref{prop:actions}, and assume that $X$ is pseudo-null. Since $X$
is an abelian quotient of the normal subgroup $\ker\pi$ and $\pi$ is a closed surjection,
conjugation induces a continuous action $\theta$ of $\Zp^{d+2}$ on $X$ by $\Zp$-linear maps with
$\theta(\pi(g))j(x)=j(gxg^{-1})$ for $g\in G$ and $x\in\ker\pi$, and $\theta(e_i)$ is
multiplication by $1+\Tser_i$. Apply \cref{lem:avoidance} to $X$ with $\sigma(l)=l+2$, $i=1$ and
the set $S$ of \cref{lem:plane-inertia}(i); as in \cref{sec:proof-C-i} its output gives a basis $v$
congruent to the standard basis with $\theta(v_{j+2})=r_j=\gamma_{j+2}(a_j)$ for $j<d$ and
$\theta(v_1)=h=\gamma_1(\beta)$, $\beta$ being the vector called $b$ there, and $v$ satisfies the
hypotheses of \cref{lem:plane-inertia}(i), which supplies constants $l,L\in\N$.

Put $R=\Rs{d+2}$, a Noetherian local ring with residue field $\Fp$, and $N=X/\sum_j(r_j-1)X$. By
\cref{lem:avoidance}(c) and (d) the modules $N/(p,h-1)N$ and $N/\nuu{n_0}(h)N$ are finite, and
$\nuu{n_0}(h)$ lies in the maximal ideal $\mathfrak m$ of $R$. For $P\in\Supp_RN$ every prime
containing $P$ and $\nuu{n_0}(h)$ lies in $\Supp_R N/\nuu{n_0}(h)N\subseteq\{\mathfrak m\}$, so the
image of $\nuu{n_0}(h)$ generates an ideal of $R/P$ primary to its maximal ideal, and
$\dim R/P\le1$ by the principal ideal theorem in $R/P$. Hence a nonmaximal $\mathfrak q\in\Supp_RN$
contains no other prime of $\Supp_RN$ and is minimal over $\Ann_RN$, and $R$, $N$ and $h$ satisfy
the hypotheses of \cref{lem:bounded-part}. Let $b_0,B$ be given by \cref{lem:uniform-reduction} for
$R,N,h$ with $a=d+1$ and $c=l$, and put $b=\max(l,b_0)$.

First the decomposition indices. Let $P$ be a maximal ideal of $\OO$ with $\rk_{\Zp}\latt P\ge2$, so
$\pi(\In P)\ne0$. By \cref{lem:plane-inertia}(i) at depth $L+1$ and index $L+1+l$, the group
$C_{L+1+l}$ lies in $\qv v{L+1}(\In P)$, and either $\pi(\In P\cap\ker\qv v{L+1})=0$ or
$(0,p^L)\in\qv v{L+1}(\In P)$; so \cref{lem:plane-inertia}(ii) with $m=L$ gives
$0<[\Zp^2:\Qv v(\Dc P)]$ and that $[\Zp\times\Zm{p^M}:\qv vM(\Dc P)]$ divides
$[\Zp^2:\Qv v(\Dc P)]$ for every $M\in\N$.

Now fix $M\in\N$ and let $q=\qv vM$, a projection whose kernel is the preimage under $\pi$ of the
span of $v_2,\dots,v_{d+1},p^Mv_1$. By \cref{lem:plane-inertia}(i), $C_n\subseteq q(\In P)$ for all
$n\ge M+l$ and all $P$ with $\pi(\In P)\ne0$. As $q(\In P)\ne0$ implies $\pi(\In P)\ne0$, $\Ram qn$
holds for $n\ge M+l$; and $q$ has nonzero finite inertia, since by \cref{lem:ramification}(i) some
$P$ has $\pi(\In P)\ne0$, and then $\In P$ contains an element with image $(p^{M+l},0)$. By
\cref{prop:recurrence}(i) and (iii) every $E_i$ is finite over $K$, and $Y$ carries a continuous
$\Lam$-module structure for which it is finitely generated, $(1+\Tser)[x]=[gxg^{-1}]$ whenever
$q(g)=(1,0)$ and $x\in\ker q$, every $J_i$ is a $\Lam$-submodule with $Y/J_i$ finite, and
$J_{i+1}=\nuu iJ_i$ and $\card{Y/J_i}=a_i$ for $i\ge M+l$.

Let $f\colon X\to Y$ be the restriction map, $f(j(x))=[x]$ for $x\in\ker\pi$. It is continuous and
$\Zp$-linear, $f(X)$ is the closed $\Zp$-span of the classes of elements of $\ker\pi$, and
$f(j(gxg^{-1}))=f(j(x))$ for $g\in\ker q$ because $Y$ is an abelian quotient of $\ker q$. For $u$ in
the span of $v_2,\dots,v_{d+1},p^Mv_1$ an element $g$ with $\pi(g)=u$ lies in $\ker q$, so
$f(\theta(u)x)=f(x)$ for all $x\in X$. Hence $f$ kills the $(r_j-1)X$ and induces an additive map
$\bar f\colon N\to Y$, which kills $(h^{p^M}-1)N$ since $h^{p^M}$ acts on $X$ as $\theta(p^Mv_1)$.
By \eqref{eq:lattice-scalars}, $\theta(v_0)$ is multiplication by a series $s\in R$; an element $g$
with $\pi(g)=v_0$ has $q(g)=(1,0)$, so $f(sx)=(1+\Tser)f(x)$. The set of $t\in\Lam$ for which some
$r\in R$ satisfies $f(rx)=tf(x)$ for all $x$ is the projection of a closed subset of $\Lam\times R$,
hence closed as $R$ is compact; it contains $\Zp$ and $\Tser$ and is closed under sums and products,
so it is $\Lam$. Next, $\pi(x)\mapsto[x]+f(X)$ for $x\in\ker q$ is well defined, as $f(X)$
contains the classes of $\ker\pi$; it is additive, and
continuous because $\pi\colon\ker q\to\pi(\ker q)$ is a closed map, hence $\Zp$-linear; it maps
$\pi(\ker q)$, the span of $v_2,\dots,v_{d+1},p^Mv_1$, onto $Y/f(X)$. Take the $p^{d+1}$ combinations
of $v_2,\dots,v_{d+1},p^Mv_1$ with coefficients in $\{0,\dots,p-1\}$, and lift their images in
$Y/f(X)$ to $z_1,\dots,z_{p^{d+1}}\in Y$; then every $y\in Y$ equals $z_i+f(x)+pu$ with $x\in X$ and
$u\in Y$. So \cref{lem:uniform-reduction} applies to $\bar f$, the $z_i$ and the $J_i$, $i\ge M+l$,
with $m=M$, $a=d+1$ and $c=l$, and since $b\ge b_0$ it gives, for every $n\ge M+b$,
\[
 J_{n+1}=pJ_n\qquad\text{and}\qquad\card{Y/J_{n+1}}\le p^B\card{Y/J_n}.
\]

Let $n\ge M+b$, so $n\ge M+l$. Multiplication by $p$ maps $J_n$ onto $J_{n+1}$ and $J_{n+1}$ onto
$J_{n+2}$, hence $J_n/J_{n+1}$ onto $J_{n+1}/J_{n+2}$, and $a_{n+1}/a_n\ge a_{n+2}/a_{n+1}$.
\Cref{prop:recurrence}(ii) with $l=n+1$ gives field witnesses at $n$ and the primary norm
$f_n\colon A_{n+1}\to A_n$, unique by \cref{prop:finite-comparison}, which is surjective with
$\ker f_n\cong J_n/J_{n+1}=J_n/pJ_n$; so $p\ker f_n=0$, $e(n)+t(f_n)=e(n+1)$, and
$p^{e(n)+t(f_n)}=a_{n+1}\le p^Ba_n=p^{B+e(n)}$ gives $t(f_n)\le B$. Thus $\Elem nB$ holds. \qed

\subsection{\texorpdfstring{Proof of \protect\cref{thm:A}}{Proof of Theorem A}}\label{sec:proof-A}

Let $\pi$ be a lattice projection of rank $d+2$, $a=d+1$ and $c=\binom a2$. By \cref{prop:actions}
the Iwasawa structures on $X$ supplied by \cref{thm:B}(i) and (ii) coincide.

(ii) Let $(M,q,n)$ be admissible. By \cref{lem:ramification}(i) some $\sigma\in\In P$, $P$ maximal,
has $\pi(\sigma)\ne0$; then $(p^n,0)\in q(\In P)$, so $q$ has nonzero finite inertia, and
admissibility gives $\Ram qn$, since $q(\In P)\ne0$ forces $\pi(\In P)\ne0$. \Cref{thm:D} gives
field witnesses at $n$ and a surjective primary norm $f_0$ with $t(f_0)<\Ln n$ if and only if
$e(n+1)\tm e(n)<\Ln n$, and with $e(n)+t(f_0)=e(n+1)$ if $t(f_0)<\Ln n$. By
\cref{prop:finite-comparison}(i) every primary norm $f\colon A_{n+1}\to A_n$ equals $f_0$. So $e(n+1)\tm e(n)=t(f)$ when
$t(f)<\Ln n$, and both readings violate the first inequality of the test otherwise. Hence the two
readings pass or fail together, which proves (ii).

(i) Fix $\varepsilon\in\{\mathrm{rank},\mathrm{val}\}$. Suppose that $X$ is pseudo-null, and let
$v,b,B$ be as in \cref{thm:B}(ii). Only finitely many primes of $K$ lie over $p$, and maximal ideals
of $\OO$ over the same prime of $K$ are conjugate under $G$; so choosing, above each of these primes
that has one, a maximal ideal $P_i$ of $\OO$ with $\pi(\In{P_i})\ne0$ gives a covering family. Put
\[
 W_0=\sum_i[\Zp^2:\Qv v(\Dc{P_i})]\bigl(\rk_{\Zp}\latt{P_i}\tm1\bigr),\qquad M=B+c+W_0+1,\qquad
 n=M+b,\qquad q=\qv vM.
\]
Then $q$ is a projection with $\ker\pi\subseteq\ker q$, and by \cref{thm:B}(ii) the triple $(M,q,n)$
is admissible and $\Elem nB$ holds: there are field witnesses at $n$ and a primary norm
$f\colon A_{n+1}\to A_n$ with $t(f)\le B$ and $e(n)+t(f)=e(n+1)$, so that $r=t(f)\le B$ in either
reading. Members with $\rk_{\Zp}\latt{P_i}\le1$ contribute $0$ to the weight $w$ with respect to $q$,
and for the others the index for $q$ divides the positive index for $\Qv v$ by \cref{thm:B}(ii);
so $w\le W_0$. Since $k<p^k$ for every $k\in\N$, we get $r+c+w\le M-1<p^M<p^M+a$ and
$r<p^M\le p^n\le\Ln n$. Thus $\Gap\pi\varepsilon$ holds.

Conversely, let $(M,q,n)$ be admissible, let a covering family with weight $w$, field witnesses at
$n$ and a primary norm $f$ satisfy the two inequalities of the test, and suppose that $X$ is not
pseudo-null.
\Cref{thm:B}(i) gives a surjective primary norm $f'\colon A_{n+1}\to A_n$ with
$e(n)+t(f')\le e(n+1)$ satisfying its alternative, and $f'=f$ because a primary norm is unique
(\cref{prop:finite-comparison}). In both readings $t(f)\le r$, since $t(f)\le e(n+1)\tm e(n)$. The
first alternative gives $\Ln n\le t(f)\le r$, contradicting $r<\Ln n$; the second gives
$p^M+a\le t(f)+c+w\le r+c+w$, contradicting $r+c+w<p^M+a$. Hence $X$ is pseudo-null. \qed

\section{Applications}\label{sec:applications}

The criteria apply in particular when $X=0$; the following corollary illustrates this case.

\begin{corollary}\label{cor:examples}
Let $\pi$ be a lattice projection of rank $d+2$ such that $\Uo J=0$ for every subgroup $J\le G$
containing $\ker\pi$ and $\pi(\In P)=\Zp^{d+2}$ for every maximal ideal $P$ of $\OO$ over $p$. Then
$\Gap\pi{\mathrm{rank}}$ and $\Gap\pi{\mathrm{val}}$ hold, and $\Tst Mqn$ holds for some $M\ge1$,
$q$ and $n$. The same conclusions hold for every lattice projection $\pi$ of rank $d+2$ if exactly
one prime ideal of $\mathcal O_K$ contains $p$ and $\Uo G=0$; if $K$ is generated over $\Q$ by a
primitive fourth root of unity and $p=2$ or $p\equiv3\pmod4$; or if $K$ is generated over $\Q$ by a
primitive third root of unity and $p=3$ or $p\equiv2\pmod3$.
\end{corollary}

\begin{proof}
The module $X=\Uo{\ker\pi}=0$ has empty support and is therefore pseudo-null, so
\cref{thm:A}(i) and \cref{thm:C}(i) give the tests. In each of the three arithmetic cases both
hypotheses hold for every lattice projection of rank $d+2$, by \texttt{unique\_prime\_layers},
\texttt{gaussian\_lattices} and \texttt{eisenstein\_lattices} of batch \texttt{B0193} of
\cite{clarelab2026math} (\cref{app:lean}).
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is the term $\binom a2+w$ in the second inequality of \cref{thm:A} attained when $d\le1$ and
$w=0$? Precisely: are there a lattice projection $\pi$ of rank $d+2$ with $d\le1$ for which $X$ is
not pseudo-null, an admissible triple $(M,q,n)$ for $\pi$ with a covering family of weight $0$, and
the primary norm $f$ of \cref{thm:B}(i), such that $t(f)<\Ln n$ and $p^M+a=t(f)+\binom a2$?
\item Does the conclusion of \cref{thm:D} survive when $\Ram qn$ fails for a prime ramified in the
line above $E_0$, that is, when $C_n\not\subseteq q(\In P)$ for some maximal ideal $P$ of $\OO$ with
$q(\In P)\cap C_0\ne0$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A path such as \texttt{B0193/Statements/Main.lean} denotes the file
\path{batches/B0193/B0193/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0193}; names in such a file are declarations of batch \texttt{B0193}, those in
\texttt{B0193/Statements/Main.lean} possibly relative to the namespace \texttt{B0193.Statements}
and all others relative to the namespace \texttt{B0193}. A path such as
\texttt{P0074/Theorems.lean} denotes the file \path{papers/P0074/lean/P0074/Theorems.lean} of
\cite{li2026math}; names in such a file are declarations of the Lake project
\texttt{papers/P0074/lean}, relative to the namespace \texttt{P0074}. Some listed declarations are
private; each of them is local to the file named with it. The batch \texttt{B0193} contains, in its
directory \path{batches/B0193/vendor/ClassFieldTheory}, the unchanged import closure, 1,117 files,
of the part of the library Nyll of Naganori Yamaguchi at commit \texttt{dd6dad14} that
\texttt{B0193} requires; its declarations used in \cref{prop:finite-comparison} are imported by
\texttt{B0193/Arithmetic/OrdinaryClassGroup.lean} and
\texttt{B0193/Arithmetic/PrimaryFrobenius.lean} and are not listed separately.

\input{leanmap}

\end{document}